\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Liouville signs and ordered factorizations on Gaussian lines},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\numberwithin{equation}{section}
\newcommand{\ind}{\mathbf 1}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ov}{\overline}
\newcommand{\E}{\mathbb E}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\newcommand{\Prob}{\mathbb P}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}

\newcommand{\cD}{\mathcal D}
\newcommand{\cV}{\mathcal V}

\newcommand{\cA}{\mathcal A}

\newcommand{\cW}{\mathcal W}
\newcommand{\cU}{\mathcal U}
\newcommand{\cF}{\mathcal F}
\newcommand{\K}{\mathbb Q(i)}
\newcommand{\OO}{\mathbb Z[i]}
\newcommand{\ra}{\mathfrak a}
\newcommand{\rb}{\mathfrak b}
\newcommand{\rf}{\mathfrak f}
\newcommand{\NN}{\mathrm N}
\newcommand{\T}{\mathbb T}
\newcommand{\wh}{\widehat}

\newcommand{\st}{\mathop{\sum}\nolimits^{*}}
\newcommand{\PD}{\mathrm{PD}}
\newcommand{\Rep}{\operatorname{Re}}
\newcommand{\Imp}{\operatorname{Im}}
\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother

\begin{document}
\begin{center}
{\LARGE\bfseries Liouville signs and ordered factorizations\\[4pt]on Gaussian lines\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $H\le N$ tend to infinity at any rate. On a line of height
$m\le H$, choose uniformly among the triples
\[
           N<n\le 2N,\qquad dr=n^2+m^2,\qquad d,r>0 .
\]
Assuming the Riemann hypothesis for Hecke characters of
$\mathbb Q(i)$, we prove that on almost every line the Liouville
signs of $d$ and $r$ are asymptotically independent and fair.
For the sign of the product each $n$ has weight
$\tau(n^2+m^2)$. The squares of the maximal sums of this
weighted sign over intervals in $[N,2N]$ have sum
$O_\varepsilon(N^2(\log N)^2H^{1/2+\varepsilon})$ over $m$.

The two signs remain asymptotically fair and independent
on average after revealing the allocation of every prime
up to $H^{o(1)}$ and every repeated prime. We give an unconditional local model for these
data. After removing the observed small primes the two
normalized counts of prime factors have independent normal
limits. The two ranked lists of logarithms have independent
Poisson--Dirichlet shapes and split the total mass uniformly.
The same limits hold with a squarefree product. The proof
estimates a formal square root of an Euler product by a
second moment over angular characters. The question about
the signs on the single line $m=1$ remains open.
\end{abstract}
\tableofcontents
\clearpage
\section{Sampling a factorization}\label{sec:results}

How often does $n^2+m^2$ have both a positive Liouville sign
and a prime factor exceeding its square root?
We give an answer when every ordered factorization counts
once. On almost every line of a growing family, the
probability of the two events together tends to
\begin{equation}\label{eq:first}
                    \log 2-\tfrac12 .
\end{equation}
We assume a Riemann hypothesis over the Gaussian field.
The family may grow as slowly as desired.

For example, $8^2+1=65$ gives the four pairs
$(1,65),(5,13),(13,5),(65,1)$. Two have signs $(+,+)$
and two have signs $(-,-)$. Every one has positive product
sign and a prime above $\sqrt{65}$. The value $9^2+1=82$
also gives four pairs of positive product sign, whereas
$10^2+1=101$ gives two pairs of negative product sign.
The signs within any one pair determine the sign of the value.
To see all four combinations we must vary $n$.
Our result gives their joint frequencies on one line at a time,
including after a restriction on the largest prime.

\subsect{The hypothesis}
For $z\in\OO$ write $\NN z=z\bar z$ and let $\NN\ra$
denote the absolute norm of an ideal. At a positive integer
$q$, let $\omega$ be a character of $(\OO/(q))^\times$
and let $k\in\Z$ satisfy $\omega(i)i^k=1$. Put
\begin{equation}\label{eq:psi}
       \psi_k((z))=\omega(z)\exp(ik\arg z)
\end{equation}
on ideals prime to $(q)$ and zero elsewhere.
We assume
\begin{equation*}\tag{R}\label{eq:R}
 \begin{gathered}
  \text{For every such character, all nontrivial zeros of the
  primitive}\\[-2pt]
  \text{Hecke $L$-function inducing it have real part $1/2$.}
 \end{gathered}
\end{equation*}
This includes type zero and the Dedekind zeta function.
Only the statements invoking \eqref{eq:R} or deductions from them
are conditional.

\subsect{Two maximal inequalities}
Let $N\ge3$, $1\le H\le N$ with $H$ integral, and put
\[
  X=N^2,\qquad L=\log X,\qquad \ell=\log L,\qquad P_m(n)=n^2+m^2.
\]
Write $\Omega(j)$ for the number of prime factors with multiplicity,
$\lambda(j)=(-1)^{\Omega(j)}$, $\mu$ for the M\"obius function
and $\tau(j)=\sum_{d\mid j}1$.

\begin{thm}\label{th:max}
Assume \eqref{eq:R}. For $f=\lambda$ or $\mu$ and every $\eps>0$,
\begin{equation}\label{eq:max}
 \bigg(\sum_{m=1}^H\sup_{I\subseteq[N,2N]}
     \abs{\sum_{n\in I}\tau(P_m(n)) f(P_m(n))}^2\bigg)^{1/2}
              \ll_\eps N L H^{1/4+\eps}.
\end{equation}
Here $I$ runs over intervals, with either convention on the
endpoints. One may impose $(n,m)=1$ in the inner sum.
\end{thm}

For instance, on any set of at least $H^{1/2+\delta}$ heights,
$\delta>0$ fixed, the average of these maxima is $o(NL)$
as $H\to\infty$. This follows by Cauchy's inequality with
$\eps<\delta/2$. We establish the natural scale of the
counting measure in Sections~\ref{sec:mass} and \ref{sec:local}.

\subsect{The two lists}
For $j\ge1$ let $p_i(j)$ be its prime factors in decreasing
order, with multiplicity and followed by ones. Write
\[
 Y_0(j)=\frac{\Omega(j)-\ell}{\sqrt\ell},\qquad
 \cP(j)=\big(L^{-1}\log p_i(j)\big)_{i\ge1}.
\]
In particular $\norm{\cP(d)}_1+\norm{\cP(r)}_1=1+O(1/L)$
when $dr=P_m(n)$ and $N<n\le2N$.
A $\PD(1)$ list is the decreasing rearrangement of
\[
      U_1,\quad (1-U_1)U_2,\quad
      (1-U_1)(1-U_2)U_3,\quad\ldots
\]
for independent uniforms $U_i$ on $[0,1]$.
Its entries sum to one almost surely.

\begin{thm}\label{th:law}
Assume \eqref{eq:R}. For each $1\le m\le H$ choose a triple of
positive integers uniformly from
\begin{equation}\label{eq:triples}
       N<n\le2N,\qquad dr=P_m(n).
\end{equation}
Consider the law on this line of
\begin{equation}\label{eq:obs}
   \big(n/N,\lambda(d),\lambda(r),Y_0(d),Y_0(r),\cP(d),\cP(r)\big).
\end{equation}
As $N,H\to\infty$ with $H\le N$, on almost every line this
law converges weakly to the law of
\begin{equation}\label{eq:limit}
      \big(W,S_1,S_2,Z_1,Z_2,U\cP,(1-U)\cQ\big),
\end{equation}
where $W$ is uniform on $[1,2]$, the $S_i$ are fair signs,
the $Z_i$ are standard normals, $U$ is uniform on $[0,1]$
and $\cP,\cQ$ are $\PD(1)$ lists.
All eight inputs are independent.
The same conclusion holds when one restricts to $(n,m)=1$
or to squarefree $P_m(n)$.
\end{thm}

We give the lists the $\ell^1$ metric. More precisely, for
each fixed $\eta>0$ the proportion of heights for which the
bounded Lipschitz distance to \eqref{eq:limit} exceeds $\eta$
tends to zero. A line with no admissible triple is counted
as exceptional. The theorem includes independence in the limit
of the product sign and the two real prime counts, even though
the exact counts determine the sign.

To obtain \eqref{eq:first}, the expected number of entries
above $1/2$ in the two limiting lists is
\[
              2\int_{1/2}^{1}(1-x)\frac{\dd x}x=2\log 2-1
\]
by the intensity formula in Section~\ref{sec:tests}.
There is at most one such entry and no atom at $1/2$.
The product sign is positive with probability $1/2$
independently. The choice of $\sqrt{P_m(n)}$ in place of
$N$ changes the logarithmic threshold by $O(1/L)$.

\subsect{How much local information can be kept?}
At a cutoff $Y\ge2$ write $j_{\le Y}$ for the entire part
of $j$ supported on primes at most $Y$, and
$j_{>Y}=j/j_{\le Y}$. Record
\begin{equation}\label{eq:record}
 E_Y(d,r)=\big(d_{\le Y},r_{\le Y},
       (p,v_p(d),v_p(r))_{p>Y,\ p^2\mid dr}\big)
\end{equation}
in increasing order of the primes in the last list.
This includes the common divisor of $d$ and $r$.
Here $v_p$ denotes the $p$-adic valuation.

For each prime take a uniform $U_p\in\Z_p$ and set
\[
 V_{p,m}=v_p(U_p^2+m^2),\qquad D_p(m)=1+\E V_{p,m}.
\]
Use independent pairs $(I_p,J_p)$ over the primes with
\begin{equation}\label{eq:model}
     \Prob(I_p=a,J_p=b')=\frac{\Prob(V_{p,m}=a+b')}{D_p(m)}
                                \quad(a,b'\ge0).
\end{equation}
There are $k+1$ pairs of sum $k$. This explains the
normalizer. For example, at $3$ on a line prime to $3$
the pair is always $(0,0)$. If $3\parallel m$, the
unweighted valuation is two with probability $1/3$
and zero otherwise. The model gives probability $2/5$
to $(0,0)$ and $1/5$ to each of $(2,0),(1,1),(0,2)$.
Let $\nu_{m,Y}$ be the law obtained by using these pairs in
\eqref{eq:record}. The last list is finite almost surely by
the root bound at primes not dividing $m$.

\begin{thm}\label{th:local}
Uniformly for $1\le m\le N$ the number of triples
\eqref{eq:triples} is
\begin{equation}\label{eq:count}
  (\kappa+o(1))NL T_m,\qquad
  \kappa=\frac{\pi}{4\zeta(2)},\qquad
  T_m=\prod_{p\mid m}\frac{D_p(m)}{D_p(1)}.
\end{equation}
If $\log Y=o(\log N)$ then, uniformly on the same lines,
the law of \eqref{eq:record} differs from $\nu_{m,Y}$ by
$o(1)$ in total variation, defined as half the sum of absolute
mass differences. Both assertions are unconditional.
\end{thm}

For the primitive version condition the model on $I_p+J_p=0$
for all $p\mid m$. For the squarefree version condition on
$I_p+J_p\le1$ at every prime. Both events are determined by
the record on its support, since $p\mid m$ and $p\mid dr$
force $p^2\mid dr$. Use $\nu_{m,Y}$ also for the model with
the specified conditioning.

\begin{thm}\label{th:full}
Assume \eqref{eq:R}. Let $N,H,Y$ tend to infinity with
$H\le N$ and $\log Y=o(\log H)$. Put
\[
       \cV=L/\log Y,\quad \ell_Y=\log\cV,\qquad
       Y_*(j)=\frac{\Omega(j_{>Y})-\ell_Y}{\sqrt{\ell_Y}} .
\]
In each of the three settings of Theorem~\ref{th:law}, on
almost every line, the joint law of \eqref{eq:record} and
\begin{equation}\label{eq:res}
   \big(n/N,\lambda(d),\lambda(r),Y_*(d),Y_*(r),\cP(d),\cP(r)\big)
\end{equation}
is at distance $o(1)$ from the product of $\nu_{m,Y}$
and the law in \eqref{eq:limit}.
The distance is the supremum of the absolute differences
of expectations over real tests bounded by one, $1$-Lipschitz
in \eqref{eq:res} for each record, with no restriction
across records. We use the sum metric on the coordinates.
\end{thm}

Thus one can choose a different test for every line and
every record. The assertion controls the mean conditional
error over records. It makes no prediction for an individual
record of vanishing probability. One can recover the full
counts by adding the observed counts to the remaining ones.
For the signs this addition simply permutes the four outcomes.

\subsect{Comparison with earlier work}
Average divisor counts at quadratic polynomials have a
long history. See \cite{McK,Lap,Ye,Ye2} for results for
fixed polynomials and further references. We use only a
leading term, keeping uniformity in $m$ and the allocations
at a growing set of primes.
For individual integers, the law of large prime factors goes
back to Billingsley \cite{Bill}. For its description by
factorial moments and extensions see
\cite{ABT,AKM,BR,BFJ}. For ordinary integers up to $X$
weighted by $\tau$, \cite[Theorem~1.1]{EG} gives both a
normal limit for the full count and a $\PD(2)$ limit for
the uncoloured list. Indeed one takes $d=0$ and $\theta=2$
in their conditions. See also \cite{Sun} for tilts by the
largest prime. In our two-colour law the intensity of a
tuple of $j$ distinct entries after forgetting the colours
is $2^j$ times \eqref{eq:intensity}, in agreement with
that parameter. Joint questions about counts and
large factors also arise for prime predecessors
\cite{OAI,Kang}. Here the probability comes from a polynomial
and a choice of one of its divisors.

The distinction between choices of measure matters even for
a single sign. In \cite{Ends} one can fix an irreducible
quadratic and obtain two fair signs on factorizations with a
divisor near the square root on a logarithmic scale and a
restriction on the least prime of the other divisor.
There the observation can include individual small primes.
Here the divisor ranges from one to the full product.
For the law on this whole range we use a growing set of lines
and \eqref{eq:R}. For the same quadratic, with each argument
counted once, see \cite{Lines,Forms}. In particular
\cite[Theorem~1.2]{Forms} gives cancellation on almost all
lines for $(\log N)^{0.614}\le H\le N/C_Q$ under the
corresponding zero hypothesis, where $C_Q$ depends on
the form. The present conclusion for all $H\to\infty$
uses the divisor weight. Section~\ref{sec:local} gives a set
of arguments of relative size tending to zero carrying
almost all its mass on typical lines. Neither theorem
settles cancellation on $n^2+1$.
For unweighted cancellation on a fixed Gaussian line under
additional hypotheses on ratios, see \cite{Offset} and
the method of \cite[Section~6]{GWX}. For averages of
multiplicative actions over shrinking angular sectors
see \cite{BG}.

\subsect{Why a second moment suffices}
The angular expansion of a line sum has frequencies up to
about $N$ for the thinnest families. We need polynomials of
length about $N^2$. A mean square based on the separation
of all the angles loses a power of $N$. Instead we take a
formal square root of the local counting series, keeping the
term where two conjugate prime directions cancel. The second
moment of the resulting polynomial has order at most $\log N$,
apart from the costs of the finite modulus and the height.
This is the logarithm present in the number of factorizations.
Even when the whole small part is recorded, with high
probability its size is $H^{o(1)}$. This allows the cost
of separating the allocations to be absorbed by the saving
in $H$.

We develop the long polynomial argument of \cite{Moll} for a
variable finite part, complex weights for the counts and primes
marked by their size and their side of the factorization.
Differentiating a cutoff leaves just one prime sum at the
scale of transition. This gives a shorter proof of the passage
to long lengths. The separation of the lines follows
\cite{Forms}. To evaluate the main term we compare a test
with a constant times the counting measure before summing over
the finite moduli. An independent hyperbola argument gives the
normalizing constant on each line and the local model.

\section{Recording prime sizes and signs}\label{sec:tests}

We first describe the constants that have to be recovered on the
lines. Colour an entry according as it belongs to the first
list or to the second. For $j$ specified colours, count ordered
choices of distinct entries, preserving these colours.

\begin{lem}\label{lem:intensity}
For the last two lists in \eqref{eq:limit}, the expected counting
measure of these choices on $(0,1)^j$ has density
\begin{equation}\label{eq:intensity}
         (1-x_1-\cdots-x_j)_+\prod_{i=1}^j\frac1{x_i}.
\end{equation}
\end{lem}

\begin{proof}
For one $\PD(1)$ list the corresponding density is
$\ind_{\sum x_i<1}\prod 1/x_i$. To check this by induction,
separate the first piece $u$ in the construction and rescale
the rest by $1-u$. For choices avoiding the first piece the
proposed density on the remaining list gives the factor
$(1-\sum x_i)_+$ after integration in $u$, in front of
$\prod 1/x_i$. For choices using the first piece at position
$i$ the induction hypothesis gives
$x_i\ind_{\sum x_i<1}$. These terms add to the proposed
density. This recursion determines the measure on any box
bounded away from zero. Indeed, after $k$ iterations the mass
left to break tends to zero almost surely. On that box both
the number of remaining choices and the integral of the
proposed density are bounded independently of $k$.
The case of zero choices starts the induction.

Condition now on $U$. The density for each colour has only
the upper bound on the sum changed, to $U$ or $1-U$.
The length of the allowed interval for $U$ gives
\eqref{eq:intensity}.
\end{proof}

\subsect{Marking only simple factors}
Fix nonnegative $j$, colours $\iota_a\in\{1,2\}$ and smooth
$\Phi_a$ supported in compact subsets of $(0,1)$ for
$1\le a\le j$. Write $v_p'=\log p/L$ for a prime $p$. For $d_1=d,d_2=r$ let
\begin{equation}\label{eq:mark}
 M(d,r)=\sum_{\substack{p_1,\ldots,p_j\ {\rm distinct}\\
          p_a\parallel dr,\ p_a\mid d_{\iota_a}}}
                 \prod_{a=1}^j\Phi_a(v_{p_a}').
\end{equation}
The empty choice has weight one. In the range of
\eqref{eq:triples}, each sum is bounded in terms of its tests.
Ignoring repeated primes here will cost no information about
the limiting lists. We show this by recovering their entire
mass from simple primes in Section~\ref{sec:limits}.

Use the parameters $H,Y,\ell_Y$ of Theorem~\ref{th:full}.
Choose $\epsilon_1,\epsilon_2\in\{1,-1\}$, $u_1,u_2\in\R$ fixed,
and put
\[
 s_i=\epsilon_i\exp(iu_i/\sqrt{\ell_Y}),\qquad
 b=\exp(-i(u_1+u_2)\sqrt{\ell_Y}),\qquad c=s_1+s_2 .
\]
Our test and its predicted mean are
\begin{align}
 A(d,r)&=b\,s_1^{\Omega(d_{>Y})}s_2^{\Omega(r_{>Y})}M(d,r), \label{eq:A}\\
 a_*&=\ind_{\epsilon_1=\epsilon_2=1}\,
     \exp(-(u_1^2+u_2^2)/2)
     \int_{(0,1)^j}\Big(1-\sum x_a\Big)_+
                            \prod_a\Phi_a(x_a)\frac{\dd x_a}{x_a}.
                                                       \label{eq:a}
\end{align}
For $j=0$ the integral is one. Taking both positive signs
and $u_1=u_2=0$ then gives the counting test $A=1$ with
$a_*=1$. Write $E=(d_{\le Y},r_{\le Y})$ for
the pair of small parts.

\begin{prop}\label{prop:test}
Assume \eqref{eq:R}. Fix $C\in C^\infty_c((0,\infty))$.
For any of the three settings of Theorem~\ref{th:full},
\begin{equation}\label{eq:test}
 \sum_{m\le H}\sum_{e'}\abs{\sum_n C(n/N)
             \sum_{\substack{dr=P_m(n)\\ E=e'}}(A(d,r)-a_*)}=o(NHL).
\end{equation}
Here $e'$ runs over all pairs of small parts, $n$ over
positive integers, and the restrictions apply to both terms.
If $\int C=0$, one may put $a_*=0$ for every test.
\end{prop}

The signs in this test are those left after the small primes
have been removed. The observation $E$ supplies the missing
signs. In Section~\ref{sec:local} we bound the cost of
retaining all repeated factors as well.

\subsect{Euler factors for the tests}
Separate $g=(n,m)$, so that $P_m(n)=g^2\NN z$ with
$z=(n+im)/g$ primitive. This means that the two coordinates
are coprime. For the squarefree restriction $g=1$.
In \eqref{eq:test} it will suffice to treat each $g$ fixed,
by \eqref{eq:g} below. For large $N$ each prime dividing
$g$ is then at most $Y$. Fix $h=(\NN z)_{\le Y}$. A choice
of $e'$ with product $g^2h$ leaves a free ordered factorization
of $(\NN z)_{>Y}$. Its contribution is the same for every
such choice, as the marks have $p>Y$ for large $N$.
In the squarefree case $h$ must be squarefree as well.

At each free prime put
\[
 B_p(a)=\sum_{b'=0}^{a}s_1^{b'}s_2^{a-b'}\qquad(a\ge0).
\]
In the squarefree case set $B_p(a)=0$ for $a\ge2$.
To implement the marks introduce variables $w_1,\ldots,w_j$
and add to $B_p(1)$ the term
\begin{equation}\label{eq:marked}
                 \sum_{a=1}^j w_a s_{\iota_a}\Phi_a(v_p').
\end{equation}
The coefficient of $\prod w_a$ in
$\prod_{p>Y} B_p(v_p(\NN z))$, multiplied by $b$,
gives the sum over the remaining factorizations of
\eqref{eq:A}. Extraction can always be made on $|w_a|=1$.
For $|w_a|\le1$ and $\NN z\ll N^2$, even the sum of absolute
weights is $O(\tau((\NN z)_{>Y}))$ since the number of
marked primes in the norm is bounded.

For \eqref{eq:max} we use instead all primes, no marks,
$s_1=s_2=-1$ and no fixed small part. The factor at
$p$ is then
\begin{equation}\label{eq:maxB}
     (-1)^a(a+2v_p(g)+1),
\end{equation}
since $dr=g^2\NN z$ and $a=v_p(\NN z)$.
For $\mu$ take $g=1$ and make the squarefree restriction.
Here we shall need a uniform estimate for $g\le\sqrt N$.
In both applications the parameter $L$ always refers to
the original scale $N$.

\section{How many choices does a line offer?}\label{sec:mass}

This section and Section~\ref{sec:local} are unconditional.
All implicit constants may depend on fixed positive upper
and lower bounds for $n/N$.
Write $\rho_m(d)$ for the number of roots of $-m^2$
modulo $d$, and $\rho(d)=\rho_1(d)$.
It is multiplicative, with two
roots at each power of a split prime, none at inert primes,
one modulo two and none modulo four.
In particular
\begin{equation}\label{eq:rho}
    \sum_{d\le x}\rho(d)\ll x,\qquad
    \sum_{d\le x}\frac{\rho(d)}d\ll\log(2x).
\end{equation}
Indeed, $\rho(d)$ counts primitive Gaussian ideals of norm
$d$, so lattice point counting gives the first bound.

\begin{lem}\label{lem:mass}
On primitive points of a line $m\le N$ and for an interval
$I$ of length $D$ in $n\asymp N$,
\begin{align}
  \sum_{\substack{n\in I\\(n,m)=1}}\tau(P_m(n))&\ll DL+N,
                                                   \label{eq:edge}\\
  \sum_{\substack{n\asymp N\\(n,m)=1}}\tau(P_m(n))^2
                         &\ll NL^{C_0}                 \label{eq:edge2}
\end{align}
with an absolute $C_0$.
The second bound holds also without the primitivity
restriction, on increasing $C_0$.
\end{lem}

\begin{proof}
A divisor on primitive points is prime to $m$ and has
$\rho(d)$ possible classes of $n$. Count only $d\ll N$,
doubling for the larger divisors. Summing
$(D/d+1)\rho(d)$ proves \eqref{eq:edge}.
For \eqref{eq:edge2} omit the bounded number of primes above
$N^{1/4}$, counted with multiplicity. Group the others into
products at most $N^{1/2}$ by starting a new group when the
next prime would take the current product above $N^{1/2}$.
Each completed group exceeds $N^{1/4}$. Thus for a fixed $B_0$
we have
\[
        \tau(P_m(n))^2\ll
               \sum_{\substack{d\mid P_m(n)\\d\le N^{1/2}}}\tau(d)^{B_0}.
\]
Use the group with the largest divisor function and
submultiplicativity. The same root count and the Euler
product for the sum with weight $\rho(d)\tau(d)^{B_0}/d$
give \eqref{eq:edge2}.

To allow nonprimitive points, use $(n,m)=g$ and sum the
same estimate at scale $N/g$ with factor $\tau(g^2)^2$.
The bound at this scale uses $\log(2N/g)$ and is trivial
for bounded $N/g$. The total loss is at most
\[
  \sum_{g\mid m}\frac{\tau(g^2)^2}{g}
    \le\prod_{p\mid m}(1+O(1/p))\ll (\log(2L))^C ,
\]
using Mertens' theorem up to $\log(2N)$ and the bound on
the number of prime factors above it.
This proves the assertion.
\end{proof}

\section{The distribution at small and repeated primes}\label{sec:local}

\begin{proof}[Proof of Theorem~\ref{th:local}]
Put $D_p^0=D_p(1)$. From the root count,
\[
   D_p(m)=\sum_{a\ge0}\rho_m(p^a)p^{-a},\qquad
   D_p^0=
    \begin{cases}
       (p+1)/(p-1)& p\equiv1\bmod4,\\
       1& p\equiv3\bmod4,\\
       3/2& p=2.
    \end{cases}
\]
If $p\mid m$, split according as $p$ divides $U_p$ or not
in \eqref{eq:model}. In the first case divide out $p^2$.
This gives
\begin{equation}\label{eq:D}
           D_p(m)=1+\frac{1+D_p(m/p)}p .
\end{equation}
In particular $1\le T_m\ll(\log(2L))^C$. A split prime
always has $D_p(m)=D_p^0$.
For any $p,m$ we have $\rho_m(p)\le2$ and
$\rho_m(p^a)/p^a\le2p^{-a/2}$ for $a\ge2$.
Indeed if $2v_p(m)\ge a$ one needs divisibility of the
other coordinate by $p^{\lceil a/2\rceil}$, and otherwise
one divides out the common power and uses $\rho$.
Thus $\sum_{a\ge1}a^2\rho_m(p^a)/p^a\ll1/p$.

\subsect{The harmonic measure on divisors}
Let $W_Y=\prod_{p\le Y} D_p(m)$, allowing $Y=1$ here.
For each fixed $a>0$, uniformly in $m\le N$ and for any
$\log Y=o(\log N)$,
\begin{equation}\label{eq:harm}
   \sum_{\substack{d\le N^a\\d_{\le Y}=1}}\frac{\rho_m(d)}d
       =(a+o(1))\frac{\kappa T_m\log N}{W_Y}.
\end{equation}
To verify this, take the measure at $\log d/\log N$ with
these weights divided by $\kappa T_m\log N/W_Y$, without
the upper bound on $d$. Its Laplace transform at $t>0$
tends to $1/t$. Indeed set $s=1+t/\log N$.
Before local changes the series is
$\sum_d\rho(d)d^{-s}=\zeta_\K(s)/\zeta(2s)$ by the
prime power counts. At $p\mid m$ or $p\le Y$ replace
the factor by the required one. The product of these
ratios at one is $T_m/W_Y$.
Evaluating at $s$ instead of one changes the logarithm by
\[
          \ll_t(\log N)^{-1}
                  \sum_{p\mid m\ {\rm or}\ p\le Y}\frac{\log p}p
                \ll_t\frac{\log(2L)+\log(2Y)}{\log N}=o(1)
\]
by the preceding moment estimate and Chebyshev's bound,
splitting the prime divisors of $m$ at $\log(2N)$.
The residue at one of the initial series is $\kappa$.

For later use, convergence on bounded intervals here follows
just from the Laplace transforms. Multiply each measure by
$e^{-x}$, push it to $[0,1]$ by $x\mapsto e^{-x}$ and use
polynomial approximation. All moments, including the total
mass, converge to those for the stated limit with the same
change. The limit in the original variable is Lebesgue
measure and has no atoms. The same argument works for complex
measures dominated in variation by positive measures with
such convergence and an atomless limit. This proves
\eqref{eq:harm}, also for exponents tending to a positive
constant, by squeezing. Uniformity follows by taking
arbitrary sequences of the parameters.

With $Y=1$ this gives
\[
                 \sum_{d\le C N}\rho_m(d)=o(NL T_m)
\]
for fixed $C$. Split at $N^{1-\delta}$, use the harmonic
sum on both pieces, then let $\delta\downarrow0$.
On $N<n\le2N$ the square root of $P_m(n)$ is between $N$
and $\sqrt5 N$. Counting divisors up to $N$ twice gives
a lower bound, and up to $\sqrt5 N$ twice an upper bound.
The rounding errors are covered by the last display.
This proves \eqref{eq:count}. The same proof for
$c_1 N<n\le c_2 N$, $0<c_1<c_2$ fixed, gives the additional
factor $c_2-c_1$.

\subsect{A lower bound for each allocation}
Consider first only the records $(d_{\le Y},r_{\le Y})$.
Write $h=d_{\le Y}r_{\le Y}$ and
$\delta=\sqrt{\log Y/\log N}$. In the model
$\E\log h\ll\sum_{p\le Y}\log p/p\ll\log Y$
by the second moment bound at the start of the proof.
Thus $h>N^\delta$ has model probability $O(\delta)$.
For each allocation with $h\le N^\delta$, count only pairs
whose smaller remaining factor is $d'\le N^{1-6\delta}$.
This gives two choices for its side since
$(d')^2<P_m(n)/h$ for large $N$. Necessarily $d'_{\le Y}=1$.

We need $hd'\mid P_m(n)$ and no further factor $p\le Y$
in the quotient. Ignore allocations of zero model probability.
For fixed $h,d'$ with $\rho_m(hd')>0$, the initial count
has main term $N\rho_m(hd')/(hd')$. The densities for
removing extra primes are multiplicative on squarefree
products by the Chinese remainder theorem, with
\[
       g_h(p)=\frac{\rho_m(p^{a+1})}{p\rho_m(p^a)},
                   \qquad a=v_p(h),\quad p\le Y.
\]
At every place with positive probability for the valuation
$a$ we have $g_h(p)\le 2/p$ and $g_h(2)\le1/2$.
For $a<2v_p(m)$ only even $a$ can occur and $g_h(p)=1/p$.
For $a\ge2v_p(m)$ use the primitive root counts.
Thus the dimension condition of the fundamental lemma
holds uniformly with dimension two by Mertens' theorem.

Apply \cite[Theorem~3.6]{Sieve} at level $N^\delta$,
whose logarithm divided by $\log Y$ tends to infinity.
The main term is multiplied by
$(1+o(1))\prod_{p\le Y}(1-g_h(p))$.
The remainder for a squarefree sieve divisor $k$ is at
most $\rho_m(hk)\rho_m(d')$ by counting residue classes.
Summed over all allocations and $d'$ the absolute errors
are bounded, up to a constant, by
\[
 \sum_{h,k\le N^\delta}\tau(h)\rho_m(hk)
                  \sum_{d'\le N^{1-6\delta}}\rho_m(d')
        \ll N^{1-2\delta} L^{C}=o(NL).
\]
Here we used $\rho_m(hk)\le hk$ and \eqref{eq:harm} with
cutoff one. Since
$\rho_m(p^a)p^{-a}(1-g_h(p))=\Prob(V_{p,m}=a)$,
summing the main terms over $d'$ by \eqref{eq:harm} and
including both sides gives
\[
        (1+o(1))\kappa T_m NL
                 \prod_{p\le Y}\frac{\Prob(V_{p,m}=v_p(h))}{D_p(m)}
\]
for each retained allocation, uniformly. The interval variant
has the same factor $c_2-c_1$ as before.
After normalization by the total mass the sum of all deficits
relative to the model tends to zero, including the discarded
model tail. The sum of the excesses is equal to the sum of
the deficits. This proves the total variation assertion so
far.
\subsect{Keeping every repeated prime}
Enlarge the cutoff first to $Y'=\max(Y,L^B)$ for a large
fixed $B$. The model probability of a repeated prime
above $Y'$ is
\[
      \ll \sum_{\substack{p>Y'\\p\mid m}}\frac1p+
                    \sum_{p>Y'}\frac1{p^2}\ll L^{1-B},
\]
using \eqref{eq:model} and the root bounds, with the
primitive count when $p\nmid m$. For the actual triples
we count $n$ first. For $p\mid m$ it is enough to count
multiples of $p$ at a total cost $O(N L^{1-B})$.
For primes not dividing $m$, up to $N^{9/10}$ the root
bound gives $O(N/L^B+N^{9/10})$ arguments.
Beyond this write
\[
                    n^2-b'p^2=-m^2,\qquad b'\ll N^{1/5}.
\]
If $b'$ is a square, factoring gives $O(\tau(m^2))$ choices
per $b'$. Otherwise the real quadratic integer
$n+p\sqrt{b'}$ generates an ideal of norm $m^2$ in the
maximal order, with at most $\tau(m^2)$ such ideals.
For a fixed ideal, ratios are positive units of norm one.
Their logarithms are separated by an absolute positive
constant, since a unit exceeding one has integral trace
at least three. Both embeddings have modulus $O(N)$
and their product in modulus is $m^2\ge1$.
Thus there are $O(\tau(m^2)\log N)$ choices per $b'$.
By Cauchy's inequality with the unrestricted second
moment in Lemma~\ref{lem:mass} all these exceptional $n$
contribute $o(NL)$ triples if $B>C_0+4$.
Projection from the enlarged cutoff now proves the theorem.
\end{proof}

\subsect{Two conditioning events}
In \eqref{eq:model} the probability of a squarefree product
is bounded below by
\[
       c\prod_{p\mid m}\frac{1-1/p}{D_p(m)}
\]
for an absolute $c>0$. Indeed at $p\nmid m$ the excluded
probability is $O(1/p^2)$ and the allowed probability
is positive. The reciprocal of the displayed bound has
bounded mean for $m\le H$ since each factor in its product
is $1+O(1/p)$, by expansion over squarefree divisors.
By Theorem~\ref{th:local}, for any fixed $\eta>0$ and all
sufficiently large $N$ we have
\begin{equation}\label{eq:lower}
  \sum_{N<n\le2N}\mu^2(P_m(n))\tau(P_m(n))\ge c_\eta N L
\end{equation}
on all but at most $\eta H$ lines, uniformly in $H\le N$.
Here $c_\eta>0$. Squarefree products are primitive, so
the same argument also gives convergence in total variation
to the conditioned local models in probability over $m$
in both cases. Conditioning costs at most a constant times
the reciprocal of the model probability on the retained lines.

\subsect{Average bounds for later truncations}
For every fixed $a>0$, $\sum_{m\le H}T_m^a\ll_a H$ by
the same divisor expansion, as $D_p(m)/D_p^0=1+O(1/p)$.
For $Y\to\infty$ the probability of a repeated prime larger
than $Y$ in the model tends to zero on average over the
heights, since
\begin{equation}\label{eq:double}
  \frac1H\sum_{m\le H}
   \bigg(\sum_{\substack{p>Y\\p\mid m}}\frac1p+
                       \sum_{p>Y}\frac1{p^2}\bigg)\ll1/Y .
\end{equation}
By Theorem~\ref{th:local} and Cauchy's inequality with
$T_m$, the total number of triples with such a prime is
$o(NHL)$, also in fixed enlarged intervals.

For $Y\to\infty$, $\log Y=o(\log H)$, put
\begin{equation}\label{eq:cap}
        D_*=\exp\big(\sqrt{\log H\,\log Y}\big)=H^{o(1)} .
\end{equation}
The number of triples with $(dr)_{\le Y}>D_*$ is $o(NHL)$
by the first moment of $\log h$ above and the same comparison.
For $0<\xi<1$ the number with a prime of $dr$ in
$(Y,Y^{1+\xi}]$ is
\begin{equation}\label{eq:buffer}
                    O(\xi NHL)+o(NHL).
\end{equation}
Apply Theorem~\ref{th:local} up to $Y^{1+\xi}$ and
use the uniform model bound $O(1/p)$ at each prime,
together with Mertens' theorem.

\subsect{Removing large common divisors}
Since $\tau(g^2d)\le\tau(g^2)\tau(d)$, the contribution of
$g>G$ in \eqref{eq:test} is
\begin{equation}\label{eq:g}
            \ll NHL\sum_{g>G}\frac{\tau(g^2)}{g^2},
\end{equation}
by applying \eqref{eq:edge} on the $H/g$ possible lines
at scale $N/g$, with $\log(2N/g)$ in place of $L$ when
necessary. This is arbitrarily small on taking $G$ large.
For a boundary interval of length $\delta N$, summing the same
estimate over all $g$ costs $O(NH(\delta L+1))$.
In particular we may approximate an indicator of a fixed
interval in the variable $n/N$ by smooth weights in
\eqref{eq:test}.

\subsect{Where the mass lies}
For a uniformly chosen integer $N<n\le2N$ we have
$\Omega(P_m(n))\le 5\ell/4$ with probability tending to one
uniformly for $m\le N$. Here are details accounting for the
dependence on $m$. Count first the distinct primes $p\le N^{1/100}$.
Their expected number is at most
$\ell+O(1+\sum_{p\mid m}1/p)=\ell+O(\log(2\ell))$
by the root counts and Mertens' theorem, splitting the
divisors of $m$ at $\log(2N)$. The variance is $O(\ell)$
by counting pairs of distinct primes modulo their product,
with total rounding error $O(N^{2/100}/N)$.
Larger primes contribute a bounded number even with multiplicity.

For the repeated powers $p^a$, $a\ge2$, first count up to
$p^a\le N^{1/10}$. The density is at most $2/p^a$
if $p\nmid m$, and at most $2p^{-a/2}$ otherwise.
For the latter bound, either $p^{\lceil a/2\rceil}\mid n$
is necessary or one divides out $p^{2v_p(m)}$ and uses the
primitive root count. The total expected contribution is
$O(1+\sum_{p\mid m}1/p)$, as the rounding costs at most
a constant times these bounds. For each of the small primes
the last power tested exceeds $N^{9/100}$. The probability
that any of them occurs is $O(N^{1/100-9/200})$.
This proves the assertion by Chebyshev's and Markov's inequalities.

On this set of arguments,
$\tau(P_m(n))\le L^{(5/4)\log 2}=o(L)$.
By \eqref{eq:lower} its probability under \eqref{eq:triples}
tends to zero in probability over the lines. Thus the
two sampling measures concentrate on disjoint sets.

\section{Hecke characters and two uses of the zero hypothesis}
\label{sec:chars}

We use the unitary convention \eqref{eq:psi}. Write
$L(s,\psi_k)$ for the series with the Euler factors at
primes over $q$ omitted. On a fixed residue class of $k$
modulo four the finite conductor of its primitive character
is constant. Indeed increasing $k$ by four multiplies by
a character unramified at every finite prime.
The conductor norm is at most $q^2$. The gamma factor, apart
from a constant and the conductor, is
$\pi^{-(s+|k|/2)}\Gamma(s+|k|/2)$.
We refer to \cite[Chapter~5]{IK} for the analytic theory and
to \cite{HLR,Gao} for angular characters and their moments.

Our use of \eqref{eq:R} includes finite twists even on lines
with small $m$. For context, the symmetric power statement in
\cite[Theorem~1.3]{OAI386} and the complex multiplication
argument in \cite[Theorem~A]{Chandler} concern in particular
the characters of type $4k$ with trivial finite part.
See \cite{Chen} and the discussion in \cite{Forms} for the
question with finite parts. We retain \eqref{eq:R} as a
hypothesis throughout.

\subsect{To the right of the critical line}
For $\psi_k$ principal set
$L^\circ(s,\psi_k)=(s-1)L(s,\psi_k)/(s+1)$, and otherwise
use $L^\circ=L$. Choose the logarithm by continuation from
large positive real part, with limit zero there.
For fixed $0<\delta<1/4$, under \eqref{eq:R},
\begin{equation}\label{eq:log}
 \log L^\circ(\sigma+it,\psi_k)
     \ll_\delta \big(\log(3q(2+|k|+|t|))\big)^{1-c_\delta}
                 \qquad (\sigma\ge1/2+\delta)
\end{equation}
with $c_\delta>0$. Indeed the functional equation, Stirling
and the absolutely convergent series on the right give
polynomial growth for the regularized function in
$1/2\le\sigma\le4$ by convexity. Omitted factors preserve
polynomial growth by the Euler product over $p\mid q$.
In the disc about $2+it$ of radius $3/2-\delta/4$ this
bounds the real part of the logarithm by $O_\delta(\log(3q(2+|k|+|t|)))$.
Use Borel--Carath\'eodory at radius $3/2-\delta/2$, and the
three circles theorem at radius $3/2-\delta$ with inner
radius $1/2$. On the inner disc the logarithm is bounded.
This proves \eqref{eq:log}. For the principal character,
when restoring the pole at $\sigma>1$ the added logarithm
has bounded imaginary part and nonnegative real part.

\subsect{A short majorant on the critical line}
Let $T$ be large, $D=\log T$ and $v_p=\log p/D$ in
Sections~\ref{sec:chars}--\ref{sec:derivative}.
At a split prime $p\nmid q$ choose a generator $\pi$ above
$p$ and put
\[
    x_p=\psi_k((\pi)),\quad y_p=\psi_k((\bar\pi)),\quad
     \chi(p)=\omega(p),\qquad x_p y_p=\chi(p).
\]
Here $\chi$ is the restriction to rational integers, a
Dirichlet character modulo $q$.
In sums over split primes we may omit all primes dividing
an auxiliary integer $g$ and all primes below a fixed $p_0$.
Denote the remaining set by $\cP_0$. The omissions and
choices of generators are fixed as $k$ varies.

\begin{lem}\label{lem:block}
Assume \eqref{eq:R}. Fix $C_1>0$, $\delta_0>0$ and let
$q,g,|t|\le T^{C_1}$, $0<|k|\le T$.
For $1\le h\le 8D/\log D$ and $F$ smooth of compact
support in $(0,\infty)$ one has
\begin{align}
  \abs{\sum_{p\in\cP_0} F(hv_p)(x_p+y_p)p^{-1/2-it}}
        &\ll h+|R_h|,                                      \label{eq:block}\\
 R_h&=\sum_{\substack{p\in\cP_0\\v_p\le\delta_0/h}}
               (\alpha_p x_p+\beta_p\ov{x_p})/\sqrt p,
           \qquad |\alpha_p|+|\beta_p|\ll h v_p .            \notag
\end{align}
The coefficients are independent of $k$ in its allowed
residue class. The bounds are uniform on bounded smooth
families with common compact support. Multiplying the
left side by a scalar multiplies the majorant by its modulus.
\end{lem}

\begin{proof}
Put $Y=D/h$. For a Schwartz function $J$ with smooth compactly
supported Fourier transform
$\wh J(v)=\int J(x)\exp(-ivx)\dd x$, the explicit formula
for the primitive character $\eta$ inducing $\psi_k$ gives
\begin{align*}
 \sum_\gamma J(Y(\gamma-t))={}&O_J(h)\\
 -\frac1{2\pi Y}\sum_{\ra}
  \frac{\Lambda_{\K}(\ra)}{\sqrt{\NN\ra}}
 \bigg\{&\eta(\ra)(\NN\ra)^{-it}\wh J\bigg(\frac{\log\NN\ra}Y\bigg)
       +\ov{\eta(\ra)}(\NN\ra)^{it}\wh J\bigg(-\frac{\log\NN\ra}Y\bigg)
 \bigg\}.
\end{align*}
Here $\Lambda_{\K}$ is the ideal von Mangoldt function
and the zeros are $1/2+i\gamma$, with multiplicity.
This is the logarithmic derivative formula applied to
$J(Y((s-1/2)/i-t))$ and the functional equation.
The gamma and conductor integrals are
$O_J(\log(3q(2+|k|+|t|))/Y)$. There is no pole since $k\ne0$.
The prime squares and the primes of degree two together
cost $O_J(1)$ by Chebyshev's bound, and higher degrees
converge absolutely. The omission of primes over $qg$
and below $p_0$ costs $O_J((1+\log(qg))/Y)$.

Choose $\wh J(v)=F(v)/v$ for positive $v$ and zero otherwise.
The degree-one terms give the sum in \eqref{eq:block}
up to the factor $-1/(2\pi)$. Majorize $|J|$ on the real axis
by a nonnegative Schwartz function $J_0$ with spectrum in
$[-\delta_0,\delta_0]$. For example take a squared modulus
with that spectrum, bounded below by one on $[-1,1]$ after
dilation and scaling. Sum its integer translates with
coefficients $\sup_{[j-1,j+1]}|J|$ at translate $j$.
The coefficients decay rapidly and the spectrum is preserved.
Now \eqref{eq:R} allows the termwise majorization of the zero
sum by the sum with $J_0$. Applying the explicit formula
a second time gives \eqref{eq:block}, since
$y_p=\chi(p)\ov{x_p}$. These constructions use bounded
seminorms on the indicated families.
\end{proof}

\subsect{The comparison with independent phases}
For allowed $k$ let $\E_T$ denote $T^{-1}$ times the sum over
$0<|k|\le T$. Under $\E_\T$ replace the $x_p$ by independent
uniform points of the unit circle, keeping $y_p=\chi(p)\ov{x_p}$.
Charge each occurrence of $x_p$ or its inverse a factor $p$,
and call the product the cost of the monomial.
For every polynomial nonnegative on the torus, of cost at most
$T^{1/2}$ per monomial and with absolute coefficient sum
$O(T^{C_2})$ for fixed $C_2$, we have
\begin{equation}\label{eq:torus}
           \E_T P\ll \E_\T P+O_{A,C_2}(T^{-A})
\end{equation}
for any fixed $A>0$.
Write $k=k_0+4j$ and majorize the interval by a smooth
nonnegative weight at scale $T$ in $j$, including $k=0$
if admissible. A monomial has frequency $4\arg z$ in $j$
for some $z\in\OO$ of norm at most $T^{1/2}$.
Unless $z$ is on an axis, its angle is at distance
$\gg T^{-1/4}$ from that set. Poisson summation gives any
power saving. An axis occurs precisely when all split prime
exponents cancel, by unique factorization. This gives
the constant term on the torus, proving \eqref{eq:torus}.

\section{The coefficient that determines the logarithm}\label{sec:root}

Assume $N^{\eta_0}\le T\le N^{1/\eta_0}$, $q,g,|t|\le N^{1/\eta_0}$
for some fixed $0<\eta_0<1$. Use $D=\log T$ as above.
The following estimate is for a smooth cutoff in the
\emph{exponent} $\log n/D$. The norm cutoff in the original
question will be handled separately by Mellin inversion.

Fix $0<\xi<1$. For the weights $\eta_p$ use either $\eta_p=1$ for every $p$, or
\begin{equation}\label{eq:smooth}
 \eta_p=\eta_\xi(\log p/\log Y),\qquad 0\le\eta_\xi\le1,
\end{equation}
where $\eta_\xi$ is smooth, zero up to one and one from
$1+\xi$ on. The implied constants may depend on this fixed
choice. In the latter case the formula for $B_p(a)$ at
free primes is extended to all split primes in $\cP_0$,
with the weights doing the exclusion.
On these primes put
\[
 Z_p(z)=1+\sum_{a\ge1} B_p(a)(x_p^a+y_p^a)z^a,
 \qquad B_p^*(z)=Z_p(z)^{1/2},\qquad z_p=\eta_p p^{-1/2-it}.
\]
The root has value one at zero. Choose $p_0$ sufficiently large
in terms of the tests. The coefficients of degree $a\ge1$
in $B_p^*$ and its logarithm have sums of absolute values
in the phase variables at most $C_3^a$ for a fixed $C_3$,
and we may suppose $C_3p_0^{-1/2+1/32}<1/2$.
Indeed $|B_p(a)|\ll a+1$ and the series for the root and
logarithm converge absolutely in a fixed small disc with
this coefficient norm.

Write $Z=\prod Z_p(z_p)$, $B=\prod B_p^*(z_p)$ as formal series.
For any such series $J$, let $[J]_W$ multiply each term of
index $n$ by $W(\log n/D)$. An occurrence of $z_p^a$ has
index $p^a$, and indices multiply, even when phases cancel.

\begin{prop}\label{prop:root}
Assume \eqref{eq:R}. For fixed $W\in C^\infty_c(\R)$ and
$\eps>0$, uniformly for $|w_a|\le1$ in \eqref{eq:marked},
\begin{equation}\label{eq:root}
       \E_T |[B]_W|^2+\E_T |[Z]_W|
             \ll_{\eps,\eta_0} L \big(qg(2+|t|)\big)^\eps .
\end{equation}
The constant can depend on the fixed tests and is uniform
for $W$ in bounded smooth families with common compact support.
\end{prop}

To deduce the second estimate from the first, take a fixed
smooth compactly supported $J_0$ equal to one from zero through
the top of the support of $W$. Apply Fourier inversion to
$W$ at the logarithm of the product. This gives
\[
    [Z]_W=\frac1{2\pi}\int_\R \wh W(\alpha)
              \left([B(t-\alpha/D)]_{J_0}\right)^2\dd\alpha ,
\]
where the argument replaces $t$ in $z_p$.
The portion $|\alpha|>T$ is negligible by rapid decay and
polynomial growth of the absolute coefficient sum up to a
fixed power of $T$. For the latter, multiply the coefficients
by $n^{-2}$ first and use absolute convergence, increasing
$p_0$ if needed. On the rest we may slightly enlarge the
allowed height range. This proves the deduction.

\subsect{The local mean}
Outside the supports of the marks,
\[
 B_p^*(z)=1+\frac{c}2(x_p+y_p)z+
 \left(\frac{B_p(2)}2(x_p^2+y_p^2)
                   -\frac{c^2}8(x_p+y_p)^2\right)z^2+O(|z|^3).
\]
Since $\E_\T x_p y_p=\chi(p)$ and
$\E_\T|x_p+y_p|^2=2$, we obtain
\begin{equation}\label{eq:local}
       \E_\T |B_p^*(z_p)|^2
       =1+\eta_p^2\frac{|c|^2-\Rep(c^2\chi(p)p^{-2it})}{2p}
                            +O(p^{-3/2}).
\end{equation}
For $c=-2$ and $\eta_p=1$, for example, the coefficient of $1/p$ is
$2-2\Rep(\chi(p)p^{-2it})$. Discarding the entire term
of degree two before taking the mean would miss the second
summand. The primes in the supports of the marks have
bounded sum of reciprocals, so their changes in the logarithm
of the product cost $O(1)$.

Define
\[
 \cU=\sum_{\substack{p\in\cP_0\\p\le T}}
             \frac{|c|^2-\Rep(c^2\chi(p)p^{-2it})}{2p}.
\]
We have $0\le\cU\ll\log(2D)$, and
\begin{equation}\label{eq:cost}
                 \exp(\cU)\ll_\eps L(q(2+|t|))^\eps .
\end{equation}
The summands majorize the corresponding ones with $\eta_p^2$ inserted.
For opposite signs $c=O(1/\sqrt{\ell_Y})=o(1)$, so
$\cU\le \log D+O(1)$ for large $N$.
Otherwise $\Rep(c^2)\ge0$ for large $N$. Put back all split
primes prime to $q$ up to $T$ for an upper bound since the
summands are nonnegative. By the Euler product,
\[
  2\sum_{\substack{p\le T\\p\equiv1\bmod4}}\frac{\chi(p)}{p^{1+2it}}
   =\log L(1+1/D+2it,\chi\circ\NN)+O(1).
\]
The prime powers and the inert primes cost $O(1)$.
The change from a sharp cutoff to the shift $1/D$ also
costs $O(1)$ by Chebyshev's bound, on splitting at $T$.
Apply \eqref{eq:log}. For a principal character the pole
adds a nonnegative real part with bounded imaginary part,
so the coefficient $-c^2/4$ makes its contribution bounded
above. The remaining term in $\cU$ is at most
$(|c|^2/4)\log D+O(1)$ by Mertens' theorem in $1\bmod4$.
Since $|c|\le2$ this proves \eqref{eq:cost}.

We prove the stronger bound $\E_T |[B]_W|^2\ll\exp(\cU)$.
Our argument follows the positive majorant and small prime
comparison of \cite[Sections~3--5]{Moll}. We give the details
for the present coefficients. In particular the finite character
need not take conjugate values on conjugate ideals.

\section{A second moment with the small primes retained}
\label{sec:short}

Take $A>4$ with the support of $W$ to the left of $A$.
Insert $\rho(v_p)z_p$ in place of $z_p$ in $B$, with
$\rho$ smooth, equal to one up to $A$, zero beyond $A+1$
and between zero and one. This has no effect after applying
$W$. Let $\kappa$ be smooth, nonincreasing, one up to one
and zero from two on. For a real $1\le h\le h_*=8D/\log D$
write
\begin{equation}\label{eq:B}
 B_h=\prod_{p\in\cP_0} B_p^*(\kappa(hv_p)z_p),\qquad
 A_h=B/B_h,\qquad J_h=h\frac{\partial}{\partial h}\log B_h .
\end{equation}
All series have finite prime support. The derivative acts
on the local weights, with $T$ held fixed.

For a series $F$ let $\cA(F)$ be the sum of absolute coefficients
including the factors $n^{-1/2}$, before combining equal
phases. A superscript $+$ will multiply terms by
$h^{\gamma h v_n}$, with $\gamma=1/1000$ and $v_n=\log n/D$.
For large $T$ this is at most $n^{1/64}$.
We use
\[
  \log A_h=\sum_{l\in\cD_h}P_l+R,\qquad J_h^+=Q+U ,
\]
where $P_l,Q$ are the parts linear at the primes.
Here $\cD_h$ consists of the powers of two up to $h$.
To form $P_l$ use the telescoping differences for
$\rho(v)-\kappa(hv)$, starting with $\rho(v)-\kappa(v)$,
then $\kappa(lv)-\kappa(2lv)$ while $2l\le h$, and finally
$\kappa(lv)-\kappa(hv)$ at the largest $l$.
Combine terms with the same $l$.

The $P_l$ are sums as in \eqref{eq:block} on
$1/2\le l v_p\le A+1$. The smooth factors from the marks
are allowed because $D/L$ stays in a fixed compact subset
of $(0,\infty)$. The extra factor $\eta_p$ in \eqref{eq:smooth} also has
uniformly bounded derivatives as a function of $l v_p$
on this support. Where it varies, $D/(l\log Y)$ lies in a
fixed compact subinterval of $(0,\infty)$. The same
observation applies at scale $h$.
The linear term $Q$ is on $1\le hv_p\le2$
with the extra factor $h^{\gamma h v_p}$. After division
by $h^{3\gamma}$ its smooth functions belong to a bounded
family, since each fixed power of $\log(2h)$ is $O(\,h^\gamma)$.
We also have
\begin{equation}\label{eq:higher}
         \cA(R)\ll\log(2h),\qquad \cA(U)\ll h^{4\gamma}.
\end{equation}
For $R$ sum $O(1/p)$ on $1/h\le v_p\le A+1$.
For $U$ the derivative costs $O(a)$ in degree $a$ and
the geometric sum from degree two is $O(h^{4\gamma}/p)$
on its prime range. Our choice of $p_0$ permits the tilt.

\begin{lem}\label{lem:mixed}
Put $\sigma_0=1/100$ and fix a smooth compactly supported
$\omega_0$ vanishing on $[3\sigma_0,\infty)$. Let $B'$ be
$[B_h^+]_{\omega_0}$ or $[B_h]_{\omega_0}$, with an additional
factor $\exp(i\alpha v_n)$ allowed in either. For nonnegative
integers $r_l$ with $\sum r_l/l\le 2A$, and $j=0,1$,
\begin{equation}\label{eq:mixed}
 \norm{B' Q^j\prod_l P_l^{r_l}}_2
  \le (2+|\alpha|)^{C_4}\exp(\cU/2+O(h))
                                  (C_5 h)^{\sum r_l}.
\end{equation}
Here $\norm{F}_2^2=\E_T |F|^2$. The linear sums may each
have a further translation in $t$ of size at most $T$.
One may also take $B'=1$, omitting $\cU$ and $\alpha$.
\end{lem}

\begin{proof}
Use Lemma~\ref{lem:block} on each linear factor.
After squaring, replace each majorant by a constant times
$l^2+|R_l|^2$, and for $Q$ by $h^{6\gamma}$ times the
corresponding expression at $h$. Together with $|B'|^2$
this gives a nonnegative polynomial. Choose $\delta_0$
so small that
\[
             6\sigma_0+2\delta_0(2A+1)<1/2 .
\]
This bounds the logarithm to base $T$ of every monomial
cost. The sum of absolute coefficients is polynomial in $T$.
Indeed a linear sum at $l$ or its majorant costs at most
$T^{C/l}(1+D)^C$ in that norm, $\sum r_l\le 2Ah$,
and $h\log D\le8D$. The cutoff on $B'$ gives polynomial
cost by absolute convergence after insertion of $n^{-2}$.
We can thus apply \eqref{eq:torus}.

Only on the independent torus do we separate $\omega_0$
by Fourier inversion. At frequency $\beta$ let
$\mathcal B$ be the full product $B_h$ with its chosen
tilt and the phase $\exp(i(\alpha+\beta)v_n)$.
By Cauchy's inequality
\[
         |B'|^2\ll_{\omega_0}
         \int_\R|\wh\omega_0(\beta)|\,|\mathcal B|^2\dd\beta .
\]
We claim
\begin{equation}\label{eq:massB}
      \E_\T|\mathcal B|^2
       \le (2+|\alpha+\beta|)^{C_6}\exp(\cU+O(h)).
\end{equation}
Apply \eqref{eq:local} with $\eta_p p^{-1/2}$ replaced by
$\tau_p=\eta_p\kappa(hv_p)h^{\gamma hv_p}/\sqrt p$ in the tilted
case, omitting the power of $h$ otherwise.
The errors sum absolutely since $\tau_p\le p^{-1/2+1/64}$.
Changing the phase before tilting costs at most a constant times
\[
       \sum_{v_p\le2}\frac{\min(1,|\alpha+\beta|v_p)}p
                         \ll\log(2+|\alpha+\beta|)
\]
in the logarithm, by splitting at $v_p=(1+|\alpha+\beta|)^{-1}$.
The removal of the marks and the change to $\kappa$ before
tilting cost $O(\log(2h))$. Finally
\[
   \sum_{v_p\le2/h}\frac{h^{2\gamma h v_p}-1}p
           \ll h^{4\gamma}\log(2h)
\]
by the mean value theorem and Chebyshev's bound.
These estimates prove \eqref{eq:massB}.

Under the normalized density proportional to $|\mathcal B|^2$
the primes remain independent and $\E x_p=O(\tau_p)$,
by the local expansions. For each of the short linear
polynomials $R_l$ the coefficients are $O(l v_p/\sqrt p)$
for $v_p\le\delta_0/l$. The mean is $O(h^{2\gamma})$
and the sum of squared coefficient bounds is $O(1)$.
Consequently its $2m$-norm for integral $m\ge1$ is
$O(h^{2\gamma}+\sqrt m)$, by the exponential bound for
independent bounded centered real variables applied to the
two components. With $B'=1$ use the same estimates with
the uniform law.
H\"older at total order $2(j+\sum r_l)=O(h)$, when positive,
now costs $O(h)$ per factor, and an extra $O(h^{3\gamma})$
at most once. This proves \eqref{eq:mixed} on integrating
against the rapidly decreasing transform.
\end{proof}

After expansion of the exponential of $\sum_l P_l$,
the factorials give
\begin{equation}\label{eq:fac}
     \sum_{\sum r_l/l\le2A}
       \prod_l\frac{(C_5 h)^{r_l}}{r_l!}
       \le \exp\left(2Ah+C_5 h\sum_l e^{-h/l}\right)
       =\exp(O(h)).
\end{equation}
We inserted $\exp(2Ah-\sum_l h r_l/l)\ge1$ and then
summed all degrees. The last sum in the exponent is bounded
because the scales are dyadic.

\section{Differentiating a cutoff}\label{sec:derivative}

The budget for \eqref{eq:torus} forced the inner cutoff in
Lemma~\ref{lem:mixed}. We remove it by varying $h$ continuously.
At a single derivative only one copy of the transition
polynomial $J_h$ is needed.

\begin{proof}[Proof of Proposition~\ref{prop:root}]
Take $\psi$ smooth, equal to one on $[0,\sigma_0]$ and zero
on $[2\sigma_0,\infty)$, with compact support. Put
\[
          F_h=[A_h[B_h]_\psi]_W,\qquad
          F=[B]_W .
\]
First,
\begin{equation}\label{eq:Fh}
       \norm{F_h}_2\le\exp(\cU/2+O(h)),\qquad
       \norm{[A_h]_{W(\cdot+b')}}_2\le\exp(O(h))
                         \quad(0\le b'\le A).
\end{equation}
Indeed, expand $A_h=\exp(R)\prod_l\exp(P_l)$.
Before separating $W$ we may impose $\sum r_l/l\le2A$,
since every index in $P_l$ has exponent at least $1/(2l)$.
Apply Fourier inversion to the total exponent, use the
absolute sum bound $\cA(\exp R)\le\exp(O(\log(2h)))$ from
\eqref{eq:higher}, and apply \eqref{eq:mixed} and \eqref{eq:fac}.
Use $B'=1$ for the second bound.

\subsect{One derivative}
In a term of $A_h B_h J_h$ let $a,b',d'$ be the three
exponents, before any phases are cancelled.
Since $h\partial_h A_h=-A_h J_h$ and
$h\partial_h B_h=B_h J_h$, the multiplier giving
$h\partial_h F_h$ on these terms is exactly
\begin{equation}\label{eq:deriv}
    W(a+b'+d')\big(\psi(b'+d')-\psi(b')\big).
\end{equation}
For the derivative of the inner factor the index of $J_h$
is subject to $\psi$. For the derivative of $A_h$ it is outside
this cutoff. Differentiation can first be done on the
finitely many indices allowed by $W$.

In \eqref{eq:deriv} only $b'\le2\sigma_0$ and
$b'+d'\ge\sigma_0$ can occur. Insert on $B_h$ a separate
smooth cutoff equal to one through $2\sigma_0$ and zero
from $3\sigma_0$ on. Replace $B_h,J_h$ by $B_h^+,J_h^+$
and multiply \eqref{eq:deriv} by
\[
           h^{-\gamma h(b'+d')}\eta_0(b'+d'),
\]
where $\eta_0$ is smooth, one from $\sigma_0$ on and zero
up to $\sigma_0/2$. This gives exactly the original terms.
To separate the three variables also insert smooth compact
cutoffs equal to one on $[0,A]$ in each variable.
For every fixed $M$, the integral of the absolute Fourier
transform of this multiplier times $(1+|\xi|)^M$ on $\R^3$
is
\begin{equation}\label{eq:tilt}
                 O_M(h^{C_M-\gamma h\sigma_0/2}).
\end{equation}
This follows by differentiation of a fixed compactly supported
smooth function times the displayed exponential.
The lower bound on $b'+d'$ is what gives the decay.

Use the same degree restriction as for \eqref{eq:Fh}.
Apply \eqref{eq:mixed} to the term $Q$ of $J_h^+$ and use
$\cA(U)\ll h^{4\gamma}$ for its remaining terms.
By \eqref{eq:fac} and \eqref{eq:tilt},
\[
          \norm{h\partial_h F_h}_2
              \ll \exp(\cU/2+C h)\,h^{-\gamma h\sigma_0/2}
\]
for a fixed $C$. The right side after division by
$\exp(\cU/2)$ is integrable against $\dd h/h$
from one to infinity.

For the Fourier inversions in this section one can discard
frequencies exceeding $T$ in modulus with error $O_M(T^{-M})$
for any fixed $M$. Indeed before applying prime majorants the
absolute coefficient sums with the degree restriction and
inner cutoff are polynomial in $T$, as in
Lemma~\ref{lem:mixed}. The bounds on $R,U$ and
\eqref{eq:fac} preserve polynomial growth. All derivatives
of fixed order of the compact multipliers are bounded by
fixed powers of $D$, including the derivative multiplier
in \eqref{eq:tilt}. Thus arbitrarily many integrations by
parts are available. These errors are absorbed above since
$h\log h\le 8D$ for large $T$.

\subsect{The terminal scale}
The primes left in $B_{h_*}$ are at most $D^{1/4}$.
Even with an additional weight $n^{1/32}$ its absolute
coefficient sum is at most $\exp(O(\sqrt D))$ by the local
geometric bounds. Hence the terms affected by $\psi$
have absolute mass
$\ll\exp(-\sigma_0 D/32+O(\sqrt D))$.
For each such term that can contribute to $F$, its exponent
translates $W$ on $A_{h_*}$ by an amount in $[0,A]$.
The second inequality of \eqref{eq:Fh} and $h_*=o(D)$ give
$\norm{F-F_{h_*}}_2=o(1)$.
Integrating the derivative and using \eqref{eq:Fh} at one
gives $\norm{F}_2\ll\exp(\cU/2)$. This and \eqref{eq:cost}
complete the proof.
\end{proof}

\Needspace{9\baselineskip}
\section{Separating the heights}\label{sec:lines}

We work at primitive scale $M=N/g$, $J=H/g$, with
$1\le g\le\sqrt N$, $g\le H$. Put $K=M/J$.
For $(x,y)=1$ write $z=x+iy$. We use the following
coefficients $a(z)$.
\begin{itemize}
\item For a fixed $h\le D_*$ and $g$ fixed with primes
at most $Y$, impose $(\NN z)_{\le Y}=h$. Take a single
allocation $e'$ of $g^2 h$ as in Section~\ref{sec:tests},
and sum the test $A$ or the counting test over the
remaining factorizations. In either case multiply by
\begin{equation}\label{eq:atten}
           \prod_{\substack{p>Y\\p\mid\NN z}}\eta_p^{v_p(\NN z)}
\end{equation}
using \eqref{eq:smooth}. Allow the squarefree restriction
when $g=1$. The coefficients vanish when the required
conditions fail.
\item For the maximal inequalities take
$\tau(g^2\NN z) f(g^2\NN z)$, $f=\lambda,\mu$, using
\eqref{eq:maxB} with $\eta_p=1$ and setting $h=1$
as a bookkeeping convention. Here no small parts are
prescribed. For $\mu$ take $g=1$.
\end{itemize}

Fix smooth $C$ supported in a compact subset of $(0,\infty)$
and put
\[
  S_\beta=\sum_{1\le y\le J}u_y
     \sum_{(x,y)=1}a(z)C(x/M)(\NN z/M^2)^{i\beta},
        \qquad \sum_y|u_y|^2\le1 .
\]
As usual $x$ runs over integers. Write $e(t)=\exp(2\pi it)$.
We define the contribution $S_\beta^0$ of the principal
character in the following decomposition. It is the character
with both $k=0$ and $\omega=1$.

\begin{prop}\label{prop:lines}
Assume \eqref{eq:R}. For $\eps>0$,
\begin{equation}\label{eq:lines}
  |S_\beta-S_\beta^0|\ll_\eps
               h^2 M L J^{1/4}(gJ(2+|\beta|))^\eps .
\end{equation}
For $a(z)=\tau(g^2\NN z) f(g^2\NN z)$ the same bound holds
for $|S_\beta|$.
Constants can depend on all fixed tests.
\end{prop}

\subsect{Short fractions}
Take $Q_0=\lfloor\sqrt J\rfloor$. Partition the circle into
measurable cells of reduced fractions $b'/q$ with $q\le Q_0$,
contained in $|\theta-b'/q|\le1/(qQ_0)$ by Dirichlet
approximation. On a cell write $\theta=b'/q+v/J$ and put
\[
 A_{b',q}(v)=\sum_{y\le J}u_y e(-y\theta),\qquad
 U(q,v)^2=\st_{b'\bmod q}|A_{b',q}(v)|^2 ,
\]
where the $u_y$ are supported on $1\le y\le J$, the
coefficient is zero off its cell, and the star indicates
reduced classes. Parseval gives
\begin{equation}\label{eq:cell}
       \sum_{q\le Q_0}\int U(q,v)^2\dd v\le J,\qquad
                   |v|\le J/(q Q_0).
\end{equation}
Insert a smooth compactly supported $G$ equal to one on $[0,1]$.
Fourier inversion on the circle replaces $u_y C(x/M)$ by
the sum over $q$ of integrals in $\dd v/J$ of
\begin{equation}\label{eq:cellid}
 W_v(z)\st_{b'\bmod q} A_{b',q}(v)e(b'y/q),\qquad
 W_v(z)=C(x/M)G(y/J)e(vy/J).
\end{equation}
Now both coordinates range over all integers with $(x,y)=1$.

Fix the part $\rb=(b_0)$ of $(z)$ supported above the primes
dividing $q$, taking a single generator for each ideal.
Write $z=b_0 z'$. The remaining $z'$ is a unit modulo $(q)$.
The original element is primitive exactly when both factors
are primitive, since their norms are coprime. On the units in
$z'$ expand the sum over $b'$ in \eqref{eq:cellid} in
multiplicative characters $\omega$ with normalized coefficients
$c_\omega$. Then
\begin{equation}\label{eq:parse}
               \sum_\omega |c_\omega|\le q U(q,v).
\end{equation}
Indeed, by Cauchy and Parseval the square of the left side
is bounded by the sum of squares of the function over the
units. Extend that sum to every residue. The map
$z'\mapsto\Imp(b_0 z')$ onto $\Z/q\Z$ has fibres of size $q$
because $b_0$ is primitive. Orthogonality gives $q^2 U(q,v)^2$.
The grouping of the numerators precedes this expansion.

\subsect{The transform of the narrow strip}
Put $z=M\exp(w/2+i\theta)$ and let
\[
 \cF_k(s;v)=\frac1{2\pi}
        \int_{\R}\int_{0}^{2\pi} e^{sw}W_v(z)
                        e^{-ik\theta}\dd\theta\,\dd w.
\]
We use inversion in $e^{ik\theta-sw}$ with measure
$\dd(\Imp s)/(2\pi)$ on a vertical line.
For $\sigma\in[1/2,2]$, $R=1+|v|$ and any $D_1>0$,
\begin{equation}\label{eq:kernel}
 |\cF_k(\sigma+it;v)|\ll_{D_1}
     (KR)^{-1}\left(1+\frac{|k|}{KR}+\frac{|t|}{R}\right)^{-D_1}.
\end{equation}
This is the Gaussian case of the phase estimate in
\cite{Forms}. Indeed the support has $\cos\theta$ bounded
below and $w,K\theta$ in a fixed compact set about the
positive axis, using $\theta\in(-\pi,\pi]$.
In $(w,l)=(w,K\theta)$ the nonlinear phase divided by $2\pi v$
is $K e^{w/2}\sin(l/K)$, with Hessian determinant $-e^w/4$.
Its derivatives and those of the amplitude are uniformly
bounded on this compact set. For $|k|/K+|t|\ll R$ use
two-dimensional stationary phase when $|v|\ge1$, and the
support bound otherwise. The constants are uniform by a finite
localization where the gradient map is invertible, since
$1/K$ ranges over a compact set including zero.
For $|k|/K+|t|$ larger than a sufficiently large multiple of
$R$, integration by parts gives any power saving.
We will also use
\begin{equation}\label{eq:zero}
 F_0(w;v)=\frac1{2\pi}\int_0^{2\pi} W_v(z)\dd\theta,\qquad
   |\partial_w^j F_0(w;v)|\ll_{j,D_1} K^{-1} R^{-D_1}.
\end{equation}
Change the angular variable to $y/J=K e^{w/2}\sin\theta$.
The resulting amplitude and its derivatives are $O(1/K)$
on fixed compact support. Integrate by parts against $e(vy/J)$.

\subsect{The character series}
For each $\omega$ the sum over the four associates of a generator
after angular inversion is zero unless $\omega(i)i^k=1$.
Otherwise it gives four times the ideal series with character
\eqref{eq:psi}. Rotation by $b_0$ contributes a phase of modulus one.
The Mellin factor from scaling is $(M^2/\NN\rb)^s$,
with an additional constant phase if $\beta\ne0$.
The series in $z'$ is evaluated at $s-i\beta$.

We may work on $|w_a|=1$ in \eqref{eq:marked} before extracting
the marks. Put $B_0=\NN\rb$. In the first case of the proposition
we need $(B_0)_{\le Y}\mid h$ and
$h'=h/(B_0)_{\le Y}$ prime to $q$. Fix also the ideal
of norm $h'$ dividing $(z')$ with primes over $p\le Y$.
There are at most $\rho(h')$ choices. The remaining ideal
must have no prime over $p\le Y$, exactly the condition
implemented by $\eta_p=0$ there. Its norm is scaled by
the extra Mellin factor $(h')^{-s}$ up to a constant phase.
For the second case take $h'=1$ with no such restriction.
The factors belonging to $\rb$ are fixed.
At primes dividing $g$ or below $p_0$ and outside $q$,
separate the remaining local factors and sum their terms
absolutely at real part $1/2$. This works also when
a prescribed factor makes an allocation impossible,
in which case we use the zero series.
Including the factors of $\rb$, these costs are at most
\begin{equation}\label{eq:extra}
        \ll_\delta g^\delta\tau(\NN\rb)^{C_7}
\end{equation}
for each $\delta>0$. Indeed a factor at $p\mid g$
in \eqref{eq:maxB} costs at most $(2v_p(g)+1)(1+O(1/\sqrt p))$
apart from the
bounded set of small primes. Use the divisor bound and
$\prod_{p\mid g}(1+C/\sqrt p)\ll_\delta g^\delta$.
The same reasoning gives
\begin{equation}\label{eq:bsum}
   \sum_{\rb\ {\rm over}\ q}
           \tau(\NN\rb)^{C_7}(\NN\rb)^{-1/2}\ll_\delta q^\delta ,
\end{equation}
where the sum uses any exponents in $\rb$.
We may always restrict to $\NN\rb\ll M^2$ by the original support.

The remaining local factors are precisely the $Z_p$ of
Section~\ref{sec:root}. We use them in two ways.
For every nonprincipal $\psi_k$ the full series apart from
\eqref{eq:extra} is holomorphic on $\Rep s'>1/2$
under \eqref{eq:R}, and on $1/2+\delta\le\Rep s'\le2$
its modulus is
\begin{equation}\label{eq:power}
              \ll_{\delta,\nu}
             \big(qg(2+|k|+|\Imp s'|)\big)^\nu
                                  \qquad(\nu>0).
\end{equation}
To verify this, take the branch $L(s',\psi_k)^c$ from
\eqref{eq:log}. With $\eta_p=1$ the unmarked local factors agree with it
to first order away from the extracted primes.
The remaining terms converge absolutely in the indicated
half-plane. At inert primes there is no degree-one term.
Removing primes dividing $g$ costs $O_{\delta,\nu}(g^\nu)$
after decreasing the exponent used in the other bounds.
For \eqref{eq:smooth} the change in the linear term in
the logarithm is
\[
 -c\sum_{p\in\cP_0}(x_p+y_p)
                 (1-\eta_\xi(\log p/\log Y))p^{-s'} .
\]
This is a smooth compact test of the exponent after extension
to negative arguments. The marks occur where $\eta_p=1$
for large $N$. Their linear terms are fixed linear
combinations of
\[
   \sum_{p\in\cP_0}(x_p+y_p)\Phi_a(v_p')p^{-s'} .
\]
For both types of sum, insert the Fourier transform of
the test and extend to the logarithm of the Hecke function
at $s'-i\alpha/L$ or $s'-i\alpha/\log Y$, respectively
for the marks or the cutoff. The higher terms and inert primes cost
$O_\delta(1)$ and the removed primes cost
$O(\sum_{p\mid g} p^{-1/2})=o(\log(2g))$ as $g\to\infty$.
This identity first holds for $\Rep s'>1$ and continues
by \eqref{eq:log} and rapid decay.
Each logarithm thus integrated is bounded in the integral
by a fixed power less than one of $\log(3q(2+|k|+|\Imp s'|))$,
up to a constant. Exponentiating proves \eqref{eq:power}.
For the last case of the proposition there are no marks
and $c=-2$, so the bound includes the principal character,
whose pole becomes a zero.

Alternatively, at real part $1/2$, insert a smooth cutoff
in $\log(\NN(z'))/\log T$ equal to one throughout the support
of the original sum and up to that support.
Its use here is only for $T\ge M^{1/2}$, so a fixed upper
endpoint suffices. For each fixed term of the extra local
factors the cutoff on the rest is just translated. We
may omit extra terms whose index already exceeds the cutoff.
Proposition~\ref{prop:root} and \eqref{eq:extra} bound the sum of absolute
values, per choice of the small ideal, over admissible $0<|k|\le T$ by
\begin{equation}\label{eq:longbound}
     \ll_\nu T L\big(qg(2+|t-\beta|)\big)^\nu
                              \tau(\NN\rb)^{C_7},
\end{equation}
for $T,|t|,|\beta|$ bounded by any fixed power of $M$,
provided $T\ge M^{1/2}$. For fixed small ideal of norm $h'$ the translation from
this factor is bounded as well. The cutoff can equally well be
chosen once in $\log(\NN(z'))/\log M$ for all such $T$,
by bounded rescaling. This is a finite sum. Its inversion
on the critical line does not require a bound there for
a reciprocal $L$-function.
\begin{proof}[Proof of Proposition~\ref{prop:lines}]
We can first suppose $|\beta|\le M^{B_1}$ for an arbitrary
fixed $B_1$. For larger $\beta$ the original sum and its
principal part are polynomially bounded independently of
$\beta$, by counting points and using the finite expansions
and the angular average \eqref{eq:zero}.
Thus we may choose $B_1$ sufficiently large in terms of $\eps$.

For $J\le\sqrt M$ and nonzero $k$ use \eqref{eq:longbound}.
The kernel \eqref{eq:kernel} confines $k$ to scale $KR\ge\sqrt M$
and $t$ to scale $R$. More precisely apply \eqref{eq:longbound}
first through $KR$ and then through $2^j KR$, $j\ge1$,
using rapid decay for the outer intervals.
One may first stop both variables at a sufficiently large
fixed power of $M$ by polynomial growth of the absolute
coefficient sum after the cutoff.
The factor $T$ in \eqref{eq:longbound} cancels the scale
$KR$ in the denominator, and the integral has length $O(R)$
with its decay. For $k=0$ and a nonprincipal character,
start on $\Rep s=2$ without a cutoff and shift to
$1/2+\delta$ using \eqref{eq:power}.
The same shift applies at the principal character in the
last case of the proposition. There the individual frequency
costs at most a constant times
\[
  \frac M{\sqrt{\NN\rb}}\,\tau(\NN\rb)^{C_7}
        (qgR(2+|\beta|))^{O(\nu)}
                 \frac{M^{2\delta}}{K},
\]
using \eqref{eq:extra} with exponent $\nu$.
The factor $K\ge\sqrt M$ absorbs the shift for
$\delta<1/4$. For $J>\sqrt M$ use the same shift of contour
at all required characters. Summing \eqref{eq:kernel} and
\eqref{eq:power} now costs $O(R)$ times
$M^{2\delta+O(\nu)}(qgR(2+|\beta|))^{O(\nu)}$ in addition
to the norm and divisor factors. We may absorb powers of
$M$ into powers of $J$ in this case.
The shifts are justified by \eqref{eq:kernel} throughout
the strip and polynomial growth of the series.

Use \eqref{eq:parse} and \eqref{eq:bsum}, summing trivially
over at most $\rho(h')\le h$ choices of the small ideal.
For each $q,v$ the total before integration in $\dd v/J$
is then bounded by
\[
       \ll_\epsilon h^2 M L(gJ(2+|\beta|))^{\epsilon/2}
                             q U(q,v) R ,
\]
where $\delta,\nu$ were chosen small enough in terms of
$\epsilon$, and $q,R\ll\sqrt J$. Finally
\begin{equation}\label{eq:costcell}
   \sum_{q\le Q_0}q^2\int_{|v|\le J/(qQ_0)}
                        (1+|v|)^2\dd v\ll J^{3/2}\log(2J).
\end{equation}
Cauchy's inequality with \eqref{eq:cell} gives
$J^{-1}\sqrt J\,J^{3/4}\sqrt{\log(2J)}$.
Absorb the logarithm into the remaining power of $J$.
\end{proof}

\section{A separate interval on every line}\label{sec:maximum}

\begin{proof}[Proof of Theorem~\ref{th:max}]
Fix a content $g\le\sqrt N$, $g\le H$, and retain the notation
$M=N/g$, $J=H/g$. The interval for each primitive coordinate
$x$ may be chosen separately for every $1\le y\le J$.
A smooth factor $C(x/M)$ supported in $[1/2,3]$ and equal
to one on $[1,2]$ may be inserted.
At each $y$, replace the interval in $x$ by the corresponding
interval in $w=\log((x^2+y^2)/M^2)$. This is an exact change
on the positive support. The derivative in $x$ is comparable
to $1/M$ throughout this support.

Convolve each indicator in $w$ with a nonnegative smooth
probability density at scale $\Delta=J^{-B}$ supported on
$[-\Delta,\Delta]$. The Fourier transforms are bounded by
\[
            \ll_j (1+|\beta|)^{-1}
                            (1+\Delta|\beta|)^{-j}
\]
for each fixed $j$, uniformly in both endpoints.
By duality in $y$, apply the last assertion of
Proposition~\ref{prop:lines} at each $\beta$, absorbing the
normalized transforms in $u_y$. For any $\epsilon'>0$
we obtain a bound
\[
             \ll_{\epsilon',B} M L J^{1/4}(gJ)^{\epsilon'}
\]
in the quadratic norm, using a sufficiently small exponent
in that proposition. Indeed the integral of the displayed
majorant times $(2+|\beta|)^\nu$ is $O_\nu(J^{B\nu})$
for $j>\nu>0$.

At the two boundaries use
$\tau(g^2\NN z)\le\tau(g^2)\tau(\NN z)$.
If $J\le L^4$, \eqref{eq:edge} on primitive points costs
$\ll\tau(g^2)M(\Delta L+1)\ll\tau(g^2)MLJ^{-1/4}$
per line for $B\ge1$. Otherwise \eqref{eq:edge2} and Cauchy
give a cost
\[
       \ll \tau(g^2)((1+M\Delta)ML^{C_0})^{1/2}
       \ll \tau(g^2)ML J^{-1/4}
\]
for $B>C_0+3$. For the term with $M\Delta$ use $J>L^4$.
For the one extra point use $J\le M$ and $M\ge\sqrt N$.
In particular the bound is uniform even at integer endpoints.
This proves the assertion for content one.

Sum over $g$ by the triangle inequality in the quadratic
norm, placing the terms for $g$ on the multiples of $g$.
For $g\le\sqrt N$ the sum converges after extracting
$NL H^{1/4+\epsilon'}$, since
$\sum_g \tau(g^2)g^{-5/4}<\infty$.
For $g>\sqrt N$ use \eqref{eq:edge}. The total is
\[
  \ll NL\sqrt H\sum_{g>\sqrt N}\tau(g^2)g^{-3/2}
             \ll_\nu NL\sqrt H N^{-1/4+\nu}.
\]
It occurs only for $H>\sqrt N$. Taking
$2\nu,\epsilon'<\eps$ proves \eqref{eq:max}.
\end{proof}

\section{Counting the remaining factors in the plane}
\label{sec:rough}

We now have to compute a main term for numbers with every
prime at most $Y$ removed. Using a harmonic measure first
will give the needed uniformity even if $\cV=L/\log Y$
tends to infinity slowly. This section does not require
\eqref{eq:R}.

Write $a_{\mathbf s}(n)$ for the sum of
$s_1^{\Omega(d)}s_2^{\Omega(r)}$ over primitive ideals of
norm $n$ and ordered pairs $dr=n$, setting it to zero
unless $n_{\le Y}=1$. We allow the squarefree restriction
on $n$. Here $\mathbf s=(s_1,s_2)$ is as in
Section~\ref{sec:tests}. Write $a_{\mathbf 1}$ for the
positive coefficients with both parameters one.
For large $Y$ the support has only split primes.
The coefficients are multiplicative, with
\[
  a_{\mathbf s}(p)=2c\quad(p>Y,\ p\equiv1\bmod4),\qquad
  |a_{\mathbf s}(p^a)|\le a_{\mathbf 1}(p^a)\le 2(a+1)
                                            \quad(a\ge1).
\]
Put
\[
   G_*=\ind_{\epsilon_1=\epsilon_2=1}\,
                  \exp(-(u_1^2+u_2^2)/2).
\]
Euler's constant is denoted by $\gamma_0$.

\begin{lem}\label{lem:rough}
Let $V$ range over a bounded smooth family with support
in a common compact subset of $(0,\infty)$. Uniformly for
$\theta=\log Z/L$ in compact subintervals of $(0,\infty)$,
\begin{equation}\label{eq:rough}
 b\sum_n a_{\mathbf s}(n)V(n/Z)
   =\frac{Z\cV^2}L
         \left(G_*e^{-2\gamma_0}\theta\int V+o(1)\right).
\end{equation}
\end{lem}

\begin{proof}
Place mass $b\,a_{\mathbf s}(n)/(n\cV^2)$ at $\log n/L$.
For fixed $t>0$ the Laplace transform is
\begin{align*}
 \frac b{\cV^2}
   \exp\bigg(2c\sum_{\substack{p>Y\\p\equiv1\bmod4}}
                     p^{-1-t/L}+o(1)\bigg)
     &=\frac b{\cV^2}
        \exp\bigg(c\int_{1/\cV}^\infty e^{-tx}\frac{\dd x}x+o(1)\bigg)\\
     &=\frac b{\cV^2}
        \exp\big(c(\log\cV-\log t-\gamma_0)+o(1)\big).
\end{align*}
Higher terms cost $O(\sum_{p>Y}p^{-2})$.
The first equality uses partial summation and Mertens'
theorem in $1\bmod4$. The supremum of the Mertens error
above $Y$ tends to zero and the exponential is monotone.
If either sign is negative then $\Rep c\to0$ or $-2$.
For positive signs,
\[
   c=2+\frac{i(u_1+u_2)}{\sqrt{\ell_Y}}
           -\frac{u_1^2+u_2^2}{2\ell_Y}+O(\ell_Y^{-3/2}).
\]
Since $\ell_Y=\log\cV$, the limit of the transform is
$G_* e^{-2\gamma_0}/t^2$. The positive majorant obtained
using $a_{\mathbf 1}$ gives the same formula with $G_*=1$.
As in \eqref{eq:harm}, on bounded intervals the measures
therefore converge to
\begin{equation}\label{eq:roughlap}
                       G_* e^{-2\gamma_0}x\dd x .
\end{equation}
In particular the positive masses up to any fixed exponent
are bounded, with the original factor $\cV^{-2}$ included.

\subsect{Removing the harmonic weight}
Insert $\log n$ in the sum of \eqref{eq:rough}.
Factoring off a prime with its logarithm gives, for a
fixed $C$ above the top of the support,
\begin{align}
 b\sum_n a_{\mathbf s}(n)(\log n)V(n/Z)
    ={}& b\sum_{l\le C Z/Y} a_{\mathbf s}(l)
      \sum_{\substack{p>Y\\p\equiv1\bmod4}}
                    2c(\log p)V(lp/Z) \notag\\
       &+o(Z\cV^2).                                      \label{eq:unlog}
\end{align}
Indeed a term with exact power $p^a$, $a\ge2$, on either
side costs, after removing the full power, at most
\[
     \ll Z\cV^2 \frac{(a+1)^2\log p}{p^a}.
\]
This uses $\sum_{l\le C Z/p^a}a_{\mathbf 1}(l)
\ll (Z/p^a)\cV^2$ by \eqref{eq:roughlap}. Summation over
$p>Y$ and $a\ge2$ gives the error. All simple terms agree.

For $\log l/L\le\theta-\delta$ with fixed $\delta>0$,
the inner sum in \eqref{eq:unlog} is
$(Z/l)(c\int V+o(1))$ by the prime number theorem in
$1\bmod4$. Here $\log Y=o(L)$ and the estimate is uniform
by partial summation. Everywhere the sum is $O(Z/l)$.
After division by $Z\cV^2$ the contribution from
$\log l/L>\theta-\delta$ is $O(\delta)+o(1)$ by the
positive version of \eqref{eq:roughlap}. Letting
$\delta\downarrow0$ gives for the normalized right side
\[
                 G_*e^{-2\gamma_0}\theta^2\int V+o(1),
\]
since $c\to2$ in the only case with $G_*\ne0$.
Uniformity at moving endpoints follows from the atomless
positive majorant limit on compact sets.
For the positive coefficients, taking a fixed smooth
majorant of $|V|$ now bounds the unweighted sum by
$O(Z\cV^2/L)$, since $\log n\asymp L$ on its support.
Replacing $\log n$ by $\theta L$ thus costs $o(Z\cV^2)$.
This proves \eqref{eq:rough}.
\end{proof}

\section{Comparing the principal terms}\label{sec:constant}

Keep $g$ fixed. For now also fix $q$ and the primitive
ideal $\rb$ of Section~\ref{sec:lines}. Write
$B_0=\NN\rb$, $X_0=M^2/B_0$.
For a primitive ideal $\ra$ prime to $(q)$ consider
factorizations $dr=g^2 B_0\NN\ra$ with the specified
squarefree convention, and $E=e'$. Let $a_1(\ra,e')$
be their number and $a_A(\ra,e')$ the sum of $A$ over them.
Here there is no attenuation \eqref{eq:atten} yet.
We restrict the allocations to product at most $D_*$,
as in \eqref{eq:cap}.

\begin{lem}\label{lem:plane}
Let $\cW$ be a bounded smooth family with common compact
support in $(0,\infty)$. Then
\begin{equation}\label{eq:plane}
  \sum_{e'}\sup_{V\in\cW}\abs{\sum_{\ra}
      (a_A(\ra,e')-a_*a_1(\ra,e'))V(\NN\ra/X_0)}
                       =o(X_0 L).
\end{equation}
If every $V$ has integral zero we may put $a_*=0$.
When both coefficients include \eqref{eq:atten} the
right side can be replaced by $O(\xi X_0L)+o(X_0L)$,
with the implied constant in the first term independent
of $\xi$.
\end{lem}

\begin{proof}
We will use
\begin{equation}\label{eq:positivecount}
  \sum_{\substack{\NN\ra\le Z\\\ra\ {\rm primitive}}}
                      \tau(\NN\ra)\ll Z\log(2Z)\qquad(Z\ge1)
\end{equation}
since a primitive ideal has $\tau(\NN\ra)$ ordered ideal
factorizations by unique factorization. Count pairs of
ideals by the lattice bound and the hyperbola method.
With a specified split prime dividing the norm the bound
is $O((Z/p)\log(2Z))$ by removing an ideal above $p$.
For fixed $g,q,\rb$ all their prime factors are eventually
at most $Y$. By summing first over the allocations,
\eqref{eq:positivecount} bounds the cost of the transition
in \eqref{eq:atten} by
\[
  \ll_{g,\rb} X_0 L \sum_{Y<p\le Y^{1+\xi}}1/p
                             \ll_{g,\rb}(\xi+o(1)) X_0 L .
\]
This proves the assertion about attenuation once the sharp
version is known.

\subsect{Inside the simplex}
Fix an allocation with product $g^2 B_0 h'$.
We may suppose $h'$ is an integer prime to $q$ with
$(h')_{\le Y}=h'$. There are $\rho(h')$ choices for the
part of $\ra$ at primes up to $Y$. In the squarefree case
keep only compatible products. For each of these choices
the remaining scale is $X_0/h'$ and the ideals counted in
Lemma~\ref{lem:rough} give exactly the unmarked sum.
Note that
\begin{equation}\label{eq:hsum}
    \sum_{e'}\frac{\rho(h')}{h'}
     \le \tau(g^2 B_0)
        \prod_{p\le Y}\sum_{a\ge0}\frac{\rho(p^a)(a+1)}{p^a}
      \ll_{g,\rb}(\log Y)^2
\end{equation}
by the linear coefficient four at split primes.
Thus errors $o(X_0\cV^2/(h'L))$ per choice are summable
to $o(X_0 L)$. Also $\log h'=o(L)$ uniformly.
In particular \eqref{eq:plane} follows with no marks
from Lemma~\ref{lem:rough} and its positive case.

For $j\ge1$ all marked primes are larger than $N^\alpha$
for a fixed $\alpha>0$. Choose a tuple of distinct split
primes and let $P=\prod p_a$. Select one of the two ideals
at each such prime and put the prime in the specified factor.
At the remaining scale $Z=X_0/(h'P)$ the sum in
\eqref{eq:rough} must now be multiplied by
\[
                   \prod_a 2s_{\iota_a}\Phi_a(v_{p_a}').
\]
We have also to exclude the primes of $P$ in the remaining
ideal. The cost of dropping this exclusion over all terms
is $o(X_0 L)$. Indeed, even dropping the small prime
exclusions in the remaining ideal, \eqref{eq:positivecount}
bounds the cost per tuple and choice of small ideal by
$O((X_0/(h'P)) L\sum_a 1/p_a)$. Use
\eqref{eq:hsum}, $p_a>N^\alpha$ and the bounded sums
of reciprocals on the supports.

First keep $\sum_a v_{p_a}'\le 1-\delta$ with fixed
$\delta>0$. Lemma~\ref{lem:rough} applies uniformly since
\[
          \frac{\log Z}L=1-\sum_a v_{p_a}'+o(1).
\]
The measures with masses $2/p$ at the split prime locations
$v_p'$ converge on compact subintervals of $(0,1)$ to
$\dd x/x$ by Mertens' theorem in $1\bmod4$.
Coincidences of marked primes have vanishing measure.
If $G_*\ne0$, all $s_{\iota_a}$ tend to one.
Consequently we obtain the multiple $a_*$ in \eqref{eq:a}
of the unmarked positive main term, with its integral
restricted to $\sum x_a\le1-\delta$.
The convergence after normalization is uniform over all
retained allocations and $V$ in the family. Equation
\eqref{eq:hsum} bounds the total errors as before.
When $\int V=0$ every main term vanishes.

\subsect{At the last possible prime sizes}
Sum over the allocations first, dropping all restrictions
on the small primes and using the upper envelope of $|V|$.
For $P$ with $\sum v_{p_a}'>1-\delta$ we have
$P\ll X_0$ on the support. Once the marked ideals are
removed, \eqref{eq:positivecount} at scale $O(X_0/P)$
costs $O_{g,\rb}((X_0/P)(1+\delta L))$.
Summing costs $O_{g,\rb}((\delta+1/L)X_0 L)$.
The omitted part of the limiting integral tends to zero
as well. Letting $\delta$ decrease to zero proves
\eqref{eq:plane}.
\end{proof}

\subsect{A summable bound for the finite moduli}
For $b_0$ generating $\rb$ let
\[
  \gamma(q,b_0)=\frac1{\varphi_i(q)}
          \st_{z'\bmod(q)} e(\Imp(b_0z')/q),\qquad
       \varphi_i(q)=|(\OO/(q))^\times|.
\]
The star here means units. A rational numerator prime to
$q$ does not change this average. Write $\mu_i$ for the
ideal M\"obius function. Then
\begin{equation}\label{eq:gamma}
  \gamma(q,b_0)=\frac1{\varphi_i(q)}
     \sum_{\substack{\rf\mid(q)\\\rf\mid\rb}}
                         \mu_i((q)/\rf)\NN\rf .
\end{equation}
Indeed expand the unit condition by inclusion and exclusion.
On multiples of a generator $a$ of a divisor of $(q)$ the
phase is trivial precisely when $q\mid b_0 a$ in $\OO$,
by testing both $1$ and $i$ as multipliers of $a$.
The complementary divisor $\rf=(q)/(a)$ gives \eqref{eq:gamma}.
For each fixed $C_8$ this implies
\begin{equation}\label{eq:gsum}
 \sum_{\rb\ {\rm over}\ q} \frac{\tau(\NN\rb)^{C_8}}{\NN\rb}
                     |\gamma(q,b_0)|\ll_\nu q^{-2+\nu}
                           \qquad(\nu>0).
\end{equation}
In fact requiring $\rf\mid\rb$ costs a factor
$\tau(\NN\rf)^{C_8}/\NN\rf$ times
$\prod_{p\mid q}(1+O_{C_8}(1/p))$ by submultiplicativity.
This cancels the norm in the numerator. The divisor count
and $q^2/\varphi_i(q)$ are $O_\delta(q^\delta)$ for any
$\delta>0$.
\begin{proof}[Proof of Proposition~\ref{prop:test}]
Fix the content $g$ first. We show that the sum of absolute
errors on the primitive lines at scale $M,J$ is $o(MJL)$,
where $g$ is fixed and $J\to\infty$.
Restrict to allocations with product at most $D_*$ and insert
\eqref{eq:atten} in both terms. The cost on returning to
the original sums is $O(\xi NHL)+o(NHL)$ by
\eqref{eq:cap}--\eqref{eq:buffer}, since the test per
factorization is bounded.

For each such allocation apply Proposition~\ref{prop:lines}
at $\beta=0$ to both terms, with its own sequence $u_y$.
There are at most $D_*^2$ allocations, and $h\le D_*$.
By duality the sum of the quadratic norms of the
nonprincipal contributions is
\[
            \ll_{g,\xi,\eps} D_*^4 ML J^{1/4+\eps}
                                =o(ML\sqrt J)
\]
for fixed $\eps<1/4$.

\subsect{Summing the absolute errors}
For one allocation the principal summand at $q,v,\rb$,
before integration in $\dd v/J$, is
\begin{equation}\label{eq:principal}
  4\gamma(q,b_0)\bigg(\st_{b'\bmod q} A_{b',q}(v)\bigg)
      \sum_{\ra}\big(a_A(\ra,e')-a_*a_1(\ra,e')\big)
                F_0(\log(\NN\ra/X_0);v).
\end{equation}
Both coefficients now include \eqref{eq:atten}.
The factor four counts generators.
By \eqref{eq:zero} and \eqref{eq:positivecount}, the inner
sum is bounded in modulus by $T_{e'}(1+|v|)^{-3}$, with
nonnegative constants independent of $v$ satisfying
\[
    \sum_{e'} T_{e'}\ll_g \tau(B_0)\frac{M^2 L}{B_0 K}.
\]
Indeed one can take a fixed multiple of $1/K$ times the
positive count in each allocation over $\NN\ra\asymp X_0$.
Summing gives the full divisor weight up to a constant by
submultiplicativity. This covers $X_0$ bounded below by
a fixed positive constant, and below that the support is
empty.

The numerator sum is at most $\sqrt q\,U(q,v)$.
For each allocation separately, at this fixed $q$ we have
$\int U(q,v)^2\dd v\le J$ by \eqref{eq:cell}.
Thus Cauchy's inequality in $v$, summation over the
allocations and \eqref{eq:gsum} bound the sum of dual norms
from $q>Q_1$ by
\[
  \ll_g \frac{M^2 L}{K\sqrt J}
                       \sum_{q>Q_1}q^{-3/2+\nu}
\]
with $\nu<1/2$. Here $M^2/(K\sqrt J)=M\sqrt J$.
These estimates allow restriction to bounded $v$ and
finitely many $\rb$ for each remaining $q$, at arbitrarily
small relative cost, uniformly in $\xi$.

For those fixed parameters apply Lemma~\ref{lem:plane}
with $V(t)=K F_0(\log t;v)$, a bounded smooth family by
\eqref{eq:zero}. Moreover
\[
         \int_0^\infty V(t)\dd t
             =\frac1\pi\int_\R C(x)\dd x
                                \int_\R G(y)e(vy)\dd y
\]
by the area element in polar coordinates.
Thus when $\int C=0$ the term with $a_A$ alone suffices.
Using \eqref{eq:cell} as above, this time with the suprema
of Lemma~\ref{lem:plane}, gives a total
$O(\xi ML\sqrt J)+o(ML\sqrt J)$ for the fixed ranges.
First let $N,H$ tend to infinity and then $\xi$ to zero
with these ranges fixed. Since their discarded tails could
be made arbitrarily small, Cauchy's inequality over heights
gives $o(MJL)$ for the sum of absolute errors.
Finally sum over bounded $g$ and use \eqref{eq:g} for
the tail. This proves \eqref{eq:test}.
\end{proof}

\Needspace{9\baselineskip}
\section{Returning to the probability on each line}\label{sec:limits}

\begin{proof}[Proof of Theorems~\ref{th:full} and \ref{th:law}]
Choose $m$ uniformly up to $H$ and then choose an allocation
$E$ with its probability on that line. Write $\E_{m,E}$
for conditional expectation given both choices, and $D_m$
for the total number of admissible triples on the line.
Assign arbitrary fixed values on empty lines, whose
proportion tends to zero by \eqref{eq:lower}.
For any nonnegative $R_m$ with $\sum_{m\le H}R_m=o(NHL)$
we have $R_m/D_m\to0$ in probability over nonempty lines.
Indeed discard at most $\eta H$ heights by \eqref{eq:lower},
then use Markov's inequality and let $\eta$ decrease to zero.

By the boundary estimate after \eqref{eq:g},
Proposition~\ref{prop:test} applies with $C$ the indicator
of $(1,2]$ and to a smooth function multiplied by this
indicator. For a piecewise smooth function of integral zero,
correct a smooth approximation by a fixed smooth function
of integral one. The coefficient of this correction tends
to zero. Apply the zero-integral assertion to the counting
test, with weight $(F-\int_1^2 F)\ind_{(1,2]}$.
For each continuous $F$ on $[1,2]$, by uniform approximation,
we obtain
\begin{equation}\label{eq:weak}
   \E_{m,E} F(n/N) A(d,r)
                 \longrightarrow a_*\int_1^2 F(w)\dd w
\end{equation}
in probability over $(m,E)$. In fact the sum over allocations
of the absolute errors in \eqref{eq:test}, divided by $D_m$,
is the mean of the corresponding absolute conditional errors
on the line. It tends to zero in probability over $m$
and is bounded, so its average tends to zero.

\subsect{Recovering the laws from simple primes}
Take the two point measures of normalized logarithms of
the primes occurring exactly once in the product, keeping
their colours, in the open interval $(0,1)$.
On each compact subinterval the number of points is bounded
deterministically, since the total mass in logarithms is
$1+O(1/L)$. Equation \eqref{eq:weak} gives the mixed
factorial moments against all the smooth tests there,
together with the two sign characters and the two
characteristic function arguments for $Y_*(d),Y_*(r)$.
By Lemma~\ref{lem:intensity} the limiting mixed moments
belong to \eqref{eq:limit}.

For precision about convergence of the random laws, take
nonnegative smooth compactly supported functions $f_1,f_2$
on $(0,1)$. The exponential of minus the sum of their
values on the two point measures is a product of the
factors $1+(\exp(-f_i(x))-1)$. Expansion gives a bounded
finite linear combination of the marked sums in
\eqref{eq:mark}, with factorial denominators. Thus the
mixed Laplace and characteristic functions converge in
probability. The distributions of the real coordinates
averaged over $(m,E)$ are tight by the ordinary continuity
theorem applied to \eqref{eq:weak} with no marks, since
the transforms are bounded. The point measures are tight for vague convergence by the
deterministic bounds on compact sets.

We recall why these assertions identify the limit in
probability. Tightness of the averaged distributions gives
tightness of the distributions of the random probability
measures. Choose compacts carrying all but
$\delta 2^{-2j}$ of the averaged mass for $j=1,2,\ldots$.
By Markov's inequality, with probability at least $1-\delta$
the random laws assign mass at most $2^{-j}$ to the
corresponding complements for every $j$.
These laws form a relatively compact set by Prokhorov's
theorem. In each subsequential limit the transforms above
have their specified constant values almost surely on a
countable determining family. One can take rational frequencies,
polynomials with rational coefficients for $F$, and a countable
dense family of nonnegative smooth tests on compact subintervals.
Uniqueness of the transforms identifies the random limiting
law almost surely with the single specified law.
This proves convergence in probability for the point measures
jointly with the other variables.

\subsect{No mass lost in the lists}
Keep first only entries in $[\delta,1-\delta]$, sorting
each colour and appending zeros. This map to finite lists
is continuous away from configurations charging an endpoint.
By \eqref{eq:intensity} the limiting process charges neither
endpoint almost surely, and the expected retained mass in
the two lists together tends, as $\delta\downarrow0$, to
\[
                  2\int_0^1(1-x)\dd x=1.
\]
The expectation of the retained mass converges in probability
for each $\delta$, by boundedness.
The complete lists have total mass $1+O(1/L)$, and deleting
entries reduces each ordered coordinate. Hence the sum of
the two $\ell^1$ distances to the truncated lists equals
the missing mass. This also accounts for repeated primes
and any logarithms exceeding $L$. For bounded Lipschitz
tests the incurred error is bounded by its expectation.
Letting $\delta$ decrease to zero gives convergence in
probability of the conditional laws in bounded Lipschitz
distance. These laws still have the signs of the remaining
factors. Multiplication by the signs of the two small parts
is an isometry at a fixed allocation and leaves the limit
invariant, so the same holds with the complete signs.

\subsect{Restoring the observations}
The conditional distance is bounded by two. Its average
over $(m,E)$ tends to zero, hence its average over $E$
on one line tends to zero in probability over $m$.
By the triangle inequality, a test varying freely with $E$
costs at most this average distance plus twice the total
variation error in the allocation probabilities. That error
tends to zero in probability by Theorem~\ref{th:local}
and the conditioning argument after it.
By \eqref{eq:double} and \eqref{eq:lower} the last list
in \eqref{eq:record} is empty with probability tending to
one in probability over the lines, both in the model and
in the data, with either restriction as well. This proves
Theorem~\ref{th:full}.

To deduce Theorem~\ref{th:law} choose $Y=3+\log H$.
Then $\log\log Y=o(\sqrt\ell)$, $\ell_Y/\ell\to1$,
and the model expectation of $\sum_{p\le Y}(I_p+J_p)$
is $O(1+\log\log Y)$ by the local moment bounds.
By Markov's inequality, conditioning on the retained lines
and total variation comparison, the observed counts divided
by $\sqrt\ell$ tend to zero in probability under the
two successive choices of line and allocation.
Since
\[
  Y_0(d)=\sqrt{\ell_Y/\ell}\,Y_*(d)
          +\frac{\Omega(d_{\le Y})-\log\log Y}{\sqrt\ell}
\]
and likewise for $r$, tightness and bounded Lipschitz
comparison give the result with the full counts.

\end{proof}

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical arguments, writing, bibliography, internal reviews
and checks. No part is claimed to have been verified and
understood by a human. The Zenodo files include a Lean check of the local
coefficient, the cutoff identity and selected finite
inequalities, and a Python check by enumeration. The analytic
proofs have not been formally verified.

\end{document}